\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools,booktabs,microtype}
\usepackage{newtxtext,newtxmath}
\usepackage[width=6.24in,height=9.07in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{enumitem}
\usepackage[hypertexnames=false,hidelinks,pdftitle={The average number of 2-torsion elements in the class groups of S4-quartic fields},pdfauthor={Manjul Bhargava}]{hyperref}
\usepackage{xurl}
\newcommand{\bsspage}[2]{\href{https://hexagonmath.org/pdf/2612.07055v1\#page=#1}{#2}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=3pt,topsep=5pt}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}

\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Nm}{\operatorname{N}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\eps}{\varepsilon}

\newcommand{\gb}{\mathfrak b}
\newcommand{\ind}{\mathbf 1}

\allowdisplaybreaks[1]
\newcommand{\SO}{\mathrm{SO}}

\newcommand{\Wdg}{\bigwedge\nolimits}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\gp}{\mathfrak p}
\newcommand{\gq}{\mathfrak q}
\newcommand{\gr}{\mathfrak r}

\newcommand{\aut}{\operatorname{Aut}}
\newcommand{\ordp}{\operatorname{ord}_p}

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}

\newcommand{\sq}{\mathcal S}

\newcommand{\Avg}{\operatorname{Avg}}
\newcommand{\SPl}{\mathcal P}

\newcommand{\EE}{\mathbb E}

\newcommand{\calH}{\mathcal H}

\newcommand{\calB}{\mathcal B}

\newcommand{\calA}{\mathcal A}

\newcommand{\calL}{\mathcal L}

\newcommand{\cont}{\operatorname{cont}}

\newcommand{\cov}{\operatorname{covol}}
\newcommand{\gD}{\mathfrak D}
\newcommand{\gR}{\mathfrak R}
\newcommand{\gC}{\mathfrak C}
\newcommand{\Torr}{\mathscr T}

\title{The average number of $2$-torsion elements\\in the class groups of $S_4$-quartic fields}
\author{Manjul Bhargava}
\date{December 18, 2026}
\begin{document}
\maketitle
\vspace{-.225in}
\begin{abstract}
We determine the average size of the $2$-torsion subgroups of the
class groups of $S_4$-quartic fields ordered by absolute discriminant.
For fields having four, two, and no real embeddings, we obtain
averages of approximately $1.24999$, $1.42525$, and $1.97163$,
respectively. If we restrict to fields of squarefree discriminant,
then the corresponding averages are $9/8$, $5/4$, and $3/2$.
We obtain analogous results for narrow class groups, and also 
allow local specifications at the finite primes. As a consequence, we
show that, for each integer $j\ge0$ and each signature, a positive
proportion of $S_4$-quartic fields have class group of $2$-rank
exactly~$j$.
\end{abstract}

\section{Introduction}

For a number field $L$, let $h_2(L)$ and $h_2^+(L)$ denote the numbers
of elements of order dividing two in the ideal class group $\Cl(L)$
and the narrow ideal class group $\Cl^+(L)$, respectively. The purpose
of this paper is to determine the averages of these two quantities
over $S_4$-quartic fields $L$, i.e., quartic fields whose normal closures
have Galois group~$S_4$.

\begin{thm}\label{q:main}
When $S_4$-quartic fields $L$ are counted up to isomorphism and
ordered by absolute discriminant, the averages of $h_2(L)$ and $h_2^+(L)$ are
\[
\begin{array}{c||c|c}
 \textup{Signature of }L&\Avg h_2(L)&\Avg h_{2_{\phantom{p}}}^+(L)\\ \hline\hline
 (4,0)^{\phantom{|^|}}\!\!\!& (185P+130Q)/272\approx1.24999 & 305P/136\approx2.67266\\[3pt]
 (2,1)& (225P+130Q)/272\approx1.42525 & 225P/136\approx1.97163\\[3.25pt]
 (0,2)& \;\;\;\;\;\;\;\;\;\;\;\;\;\;\;225P/136\approx1.97163 & \,225P/136\approx1.97163 ,
\end{array}
\]
where
\[
  P=\prod_{p>2}(1+b_p),\qquad
  Q=\prod_{p>2}\big(1+(-1)^{(p-1)/2}b_p\big),\qquad
  b_p=\frac{p+1}{p^3+p^2+2p+1}.
\]
\end{thm}

Thus the average size of the $2$-torsion subgroup of the class group
of a totally real $S_4$-quartic field is remarkably close to $5/4$,
the corresponding average for totally real cubic fields~\cite[Theorem~5]{bh}.
It is, however, strictly smaller than $5/4$ (see Section~\ref{q:eval}).
If we allow all three signatures, then the averages in Theorem~\ref{q:main}
are $(577P+182Q)/544\approx1.57164$ and $233P/136\approx2.04174$,
respectively, since the three signatures occur in the proportions
$1:6:3$ \cite[Theorem~1]{bh}.

The Euler products in Theorem~\ref{q:main} have a natural interpretation.
Following~\cite[\S3.1]{bh}, we say that a finite prime $p$ is
\emph{overramified} in $L$ if $p\OO_L$ is the square of an ideal,
i.e., if all the ramification indices above $p$ are even.
We treat the infinite place separately. For each signature, the
probability that $p$ is overramified is precisely $b_p$, by
\cite[(35) and (37)]{bh} or~\cite[Theorem~5.3]{mass}.

Suppose, for example, that an odd prime $p$ is overramified in
$L$. Then adjoining the square root of $(-1)^{(p-1)/2}p$ to $L$
gives a quadratic extension unramified at all finite places. Thus
each such prime gives a nontrivial quadratic character of $\Cl^+(L)$.
If $L$ has a real embedding, this character comes from $\Cl(L)$
precisely when $p\equiv1\pmod4$. This distinction between the
two residue classes accounts for the factor $(-1)^{(p-1)/2}$
in the product~$Q$.

By class field theory and Kummer theory the $h_2^+(L)$ quadratic
characters of $\Cl^+(L)$, including the trivial character,
correspond to the squareclasses $\xi$ of $L$ for which
$L(\sqrt\xi)/L$ is unramified at all finite places. We call
these squareclasses {\it unramified}. The $h_2(L)$ characters coming
from $\Cl(L)$ correspond to those positive at every real place.
We call a character \emph{rational} if its squareclass has a
rational representative. Let $G(L)$ be the group of rational
characters of $\Cl^+(L)$ and $G_0(L)$ the subgroup coming from
$\Cl(L)$. A rational squareclass has the same sign at every real
place. Let $u(L)$ count all unramified squareclasses with this
property, so that $u(L)=h_2^+(L)$ if $L$ is totally imaginary.

Our next result gives the contributions of the rational and the
remaining characters separately. It is convenient to put
\[
    w(L)=2^{\#\{p<\infty:\,p\text{ is overramified in }L\}}.
\]
At each prime $p$, prescribe a nonempty set of quartic \'etale
algebras over $\Q_p$ up to isomorphism. Following~\cite[\S1]{bsw},
we call the resulting family \emph{acceptable} if, for all sufficiently
large $p$, it allows every algebra of discriminant exponent zero or one.

\begin{thm}\label{q:local}
As $L$ ranges over any acceptable family of $S_4$-quartic fields of a given
signature, ordered by absolute discriminant, we have
\begin{align*}
          \Avg h_2(L)   &=\Avg |G_0(L)|+c\,\Avg w(L),\\
          \Avg u(L)   &=\Avg |G(L)|+c'\,\Avg w(L),\\
          \Avg h_2^+(L) &=\Avg |G(L)|+c^+\,\Avg w(L),
\end{align*}
where
\[
\begin{array}{c|ccc}
        &(4,0)&(2,1)&(0,2)\\ \hline
 c  & 1/8&1/4&1/2\\
 c' & 1/4&1/2&1/2\\
 c^+&   1&1/2&1/2 .
\end{array}
\]
The averages on the right are obtained by choosing the allowed
algebras $L_p=L\otimes\Q_p$ independently at the various primes $p$,
with probabilities proportional to $|\disc L_p|_p/|\aut L_p|$.
\end{thm}

It is worth noting that Cohen and
Martinet~\cite[pp.~128, 135]{CM} did not make predictions for the averages occurring in Theorem~\ref{q:main}.  In their terminology, $2$ is a \emph{good} prime for
$S_3$-cubic fields but a \emph{bad} prime for $S_4$-quartic fields.
Their heuristics thus omit the $2$-primary part of the class group
of an $S_4$-quartic field. We know of no subsequent heuristic
predicting the averages in Theorem~\ref{q:main}.

One difference between the 2-torsion in the class groups of cubic and quartic fields is particularly striking. For cubic fields of fixed
signature,  Varma and the author~\cite[Theorem~1]{bv} showed that
imposing local conditions at finitely many primes leaves the 
average sizes of the 2-torsion in class groups and narrow class groups unchanged. For $S_4$-quartic fields, however, Theorem~\ref{q:local}
shows that ramification at a single prime can change both averages.

Indeed, if no finite prime is overramified, as for fields of squarefree
discriminant, then $|G_0(L)|=|G(L)|=w(L)=1$ by~\eqref{q:G} below.
Thus $h_2(L)$ averages $9/8$, $5/4$, and $3/2$, respectively.
If the only overramified finite prime is an odd prime $p$,
these averages double for $p\equiv1\pmod4$ and become
$5/4$, $3/2$, and $3$ for $p\equiv3\pmod4$.

\pagebreak 
It was shown by Shankar, Siad, Swaminathan, and the author~\cite[Theorem~1]{bsss} that infinitely many cubic
fields have class groups of $2$-rank exactly one. More recently, using the first two moments of the size of the $2$-torsion subgroup, Shankar, 
Swaminathan, and the author~\cite[\bsspage{2}{Corollary~1.3(i)}]{cm}
showed that a positive proportion of cubic fields of each
signature have this property. 

In the quartic case, by prescribing the
overramified primes, we obtain such a result for \emph{every} rank.

\begin{cor}\label{q:ranks}
For every integer $j\ge0$, a positive proportion of $S_4$-quartic
fields of each signature, ordered by absolute discriminant, have
class groups of $2$-rank exactly $j$.

More precisely, let $p_1,\ldots,p_j$ be distinct primes congruent
to $1$ modulo $4$. Among the $S_4$-quartic fields in which these are
precisely the overramified finite primes, the fields with class group
of $2$-rank $j$ have lower density at least $7/8$, $3/4$, and $1/2$
in signatures $(4,0)$, $(2,1)$, and $(0,2)$, respectively.
\end{cor}

\begin{proof}
Since $L$ has no quadratic subfield, the products of subsets of
$p_1,\ldots,p_j$ give $2^j$ distinct squareclasses in $L$.
They give all of $G_0(L)$. Indeed a rational squareclass giving
an unramified extension of $L$ can ramify over $\Q$ only at
$p_1,\ldots,p_j$, by~\eqref{q:G} below, and a quadratic discriminant
supported on these primes is a product of a subset of them. Thus
$|G_0(L)|=w(L)=2^j$, and Theorem~\ref{q:local} gives
\[
             \Avg\frac{h_2(L)}{2^j}=1+c .
\]
The quotient is a power of two, equal to one precisely when the
$2$-rank is $j$. Hence the upper density of fields of larger rank
is at most $c$. Finally, the family in question has positive density
in each signature by~\cite[Theorem~2]{bsw}, since its density is
$\prod_{i=1}^j b_{p_i}\prod_{p\notin\{p_1,\ldots,p_j\}}(1-b_p)$
and $\sum_p b_p$ converges.
\end{proof}

Taking $j=0$, we obtain lower bounds of $7/8$, $3/4$, and $1/2$
for the proportions of fields of odd class number when no finite
prime is overramified. The proof applies equally to the subfamily of
fields of squarefree discriminant.

\subsection{The relation with the second moment of 2-torsion for cubic fields}

To see how a second moment enters the problem, fix a non-Galois
cubic field $K$ and consider the quartic fields $L$ with cubic
resolvent $K$ and discriminant equal to that of $K$. Write
$h=h_2(K)$ and $h^+=h_2^+(K)$. By Heilbronn's
correspondence~\cite{heilbronn} (see also~\cite[Proposition~2.4]{kla}),
there are $h^+-1$ such fields $L$, one for each nontrivial quadratic
character of $\Cl^+(K)$. We shall show in Section~\ref{q:lift}
that each of these fields has $h_2^+(L)=h^+/2$. Thus
\[
 \sum_{\substack{L\ {\rm with\ resolvent}\ K\\ \disc L=\disc K}}
                    h_2^+(L)=\frac{(h^+-1)h^+}{2}.
\]

We may also separate the signatures. For example, if $K$ is
totally real, precisely $h-1$ of these quartic fields are totally
real, corresponding to the nontrivial characters of $\Cl(K)$
as in~\cite[\S3.1 and (38)]{bh}.
Thus the average of $h_2^+(L)$ over the totally real quartic
fields in question is
\[
        \frac{\Avg(hh^+)-\Avg h^+}{2(\Avg h-1)}
                 =\frac{3-2}{2(5/4-1)}=2,
\]
where the averages on the left are over totally real non-Galois
cubic fields. Here we have used the first moments of~\cite[Theorem~5]{bh}
and~\cite[Theorem~1]{bv} and the mixed moment of~\cite[\bsspage{1}{Theorem~1.2}]{cm}.
Cyclic cubic fields contribute negligibly to these moments,
as observed just after~\cite[\bsspage{3}{Theorem~1.4}]{cm}.

A similar phenomenon occurs in the study of $3$-torsion. If the
class group of a quadratic field of discriminant $d$ has $h'$
elements of order dividing three, then by Hasse~\cite{hasse} there
are $(h'-1)/2$ cubic fields of discriminant $d$. Gerth~\cite[Theorem~3.4]{gerth}
showed that each has $h'/3$ such elements. This relation was used
in~\cite[\S1.1]{cubic} to pass from the second moment for quadratic
fields~\cite{quadratic} to the first moment for cubic fields.

For a general $S_4$-quartic field $L$, we have $\disc L=t^2\disc K$,
where the prime divisors of $t$ are precisely the finite primes
overramified in $L$ (see~\eqref{q:t} below). The quadratic character $\eta$ of $K$ determining
$L$ ramifies above each prime dividing $t$. We shall see that a
second quadratic character $\beta$ of $K$ arises from a character
of $\Cl^+(L)$, and that $\beta$ too may ramify above these primes.
The principal new difficulty is to extend the count of pairs
in~\cite[\bsspage{69}{Theorem~18.1}]{cm} to allow such ramification.

\subsection{Outline of the proof}

The three embeddings of $K$
correspond to the three partitions of the four embeddings of $L$
into two pairs. Given a squareclass $\xi$ of $L$ representing a
character of $\Cl^+(L)$, form the six products $\xi_i\xi_j$ of its
conjugates. The six unordered pairs index the embeddings of the
sextic field $K(\sqrt\eta)$, and the six products give an element
of this field. Now $\Nm_{L/\Q}\xi$ is a square, since the norm
character is unramified at every finite prime of $\Q$. Hence
complementary pairs give the same squareclass. We shall show that
this class comes from a squareclass $\beta$ of $K$ of square
norm, determined up to multiplication by $\eta$.

The character is rational precisely when $\beta$ can be taken
to be trivial. To count the remaining characters, we must therefore
count the independent pairs $(\eta,\beta)$ admitting a lift and
find the number of characters giving rise to each such pair.
The lifts of a pair are the twists of any one lift by $G(L)$.
Each character occurs twice, once for $\beta$ and once for
$\eta\beta$. When we divide the resulting count by the number of
quartic fields, the local factor at each finite prime is two if
the prime is overramified and one otherwise. This accounts for $w(L)$ in Theorem~\ref{q:local}.

To count the pairs, we choose a primitive vector, or \emph{mark},
in an ideal associated to each character. In~\cite[\bsspage{8}{Theorem~2.1}
and \bsspage{11}{Proposition~2.3}]{cm}, two ternary lattices
obtained from these data were glued together to give the lattice
of alternating forms in four variables. At a prime where either
character ramifies, the discriminant groups of the two lattices
need no longer be isomorphic. We keep the first lattice and allow
a bounded change in the second. With suitable weights, the change
in the finite measures cancels the change at infinity.

We can then use the count of frames in~\cite[\bsspage{64}{Proposition~16.3}]{cm}.
A sieve removes the frames that fail the required conditions at
large primes. Finally we let the two marks range over regions of
the same growing size. Although the number of markings can vary
considerably from one pair to another, the total error in estimating
it by volume times the density of primitive vectors is small, as
in~\cite[\bsspage{67}{Proposition~17.1}]{cm}.

If $L$ has a real embedding, a character counted by $u(L)$
comes from $\Cl(L)$ precisely when its common sign is positive.
For the nonrational characters we express this sign as a product
of local signs. An involution on the real space of frames then
shows that the two signs occur equally often in the limit.

We carry out the lifting in Section~\ref{q:lift} and the count of
pairs in Sections~\ref{q:pairs}--\ref{q:count}. After treating the
real sign in Section~\ref{q:sign}, we deduce Theorem~\ref{q:local}
in Section~\ref{q:deduce} and Theorem~\ref{q:main} in
Section~\ref{q:eval}.

\section{Lifting a quadratic character}\label{q:lift}

Let $L$ be an $S_4$-quartic field with cubic resolvent $K$,
and let $\eta$ be the quadratic character of $K$ corresponding
to $L$. Our object in this section is to describe the quadratic
characters of $\Cl^+(L)$ in terms of quadratic characters of $K$.
We shall see that, modulo the rational characters, the former
are in natural bijection with certain unordered pairs
$\{\beta,\eta\beta\}$ of quadratic characters of $K$ of square
norm. The question of which $\beta$ arise can be answered
entirely locally. At a finite prime $p$ that is not overramified
in $L$, the condition is simply that $\beta$ be unramified
above $p$. We shall determine the corresponding condition at
the overramified primes and show that the resulting local
conditions are together sufficient.

\subsection{The four embeddings and the cubic resolvent}

Let $K$ be a non-Galois cubic field. We write $V$ for the space
of $\F_2$-valued functions of sum zero on the three embeddings of
$K$ in $\overline{\Q}$. The space of all functions on these
embeddings is the direct sum of $V$ and the constants. The dot product induces on
$V$ a nondegenerate alternating form $[\, ,\,]$. By Kummer theory and Shapiro's
lemma
\[
      H^1(\Q,V)=\ker\big(\sq(K)\xrightarrow{\Nm}\sq(\Q)\big),
             \qquad \sq(A)=A^\times/A^{\times2}.
\]
We use the same description over completions. We write the group law of squareclasses
additively or multiplicatively as convenient.

Let $L$ be an $S_4$-quartic field with cubic resolvent $K$.
We call its four embeddings the four letters. Each of the three
partitions into two pairs gives an embedding of $K$ and also an
involution interchanging the letters of each pair. Together with
the identity these involutions form a group acting simply
transitively on the four letters. Identify the involution corresponding to the
$i$th partition with the nonzero vector of $V$ having $i$th
coordinate zero. On choosing an origin, the Galois action on the
four letters takes the form $v\mapsto a(g)+gv$. Changing the origin
adds a coboundary to $a$.

In this way the $S_4$-quartic fields with resolvent $K$ correspond
to the nonzero classes $\eta=[a]\in H^1(\Q,V)$
(see Baily~\cite[\S2]{baily} and Cohen and Thorne~\cite[Theorem~2.2]{ct}).
Indeed the translation subgroup of the
image is either $V$ or trivial by irreducibility. In the latter
case the image is an $S_3$ and fixes the unique letter fixed by
its normal subgroup of order three, whence $\eta=0$. Moreover
$K$ has no nontrivial automorphism. Over a completion the same construction gives all quartic
\'etale algebras with the given resolvent algebra, provided we
allow the zero class and take orbits under the automorphisms
of the resolvent.

Write $D_H=|\disc H|$. The six unordered pairs
of letters, which we call edges, give the quadratic extension $E=K(\sqrt\eta)$, since the two pairs
in the $i$th partition are the level sets of $v_i$.
This description also gives the discriminant formula of Cohen and Thorne.
Indeed the permutation character on the six pairs plus the trivial
character is the sum of the permutation characters on four and
three letters. Consequently
\[
             D_L D_K=D_E=D_K^2\Nm\mathfrak d_{E/K}
\]
by the conductor--discriminant formula. The signs of the permutations
on four and three letters agree. Thus $\disc L$ and $\disc K$ have the same squareclass. It follows that for a positive
integer $t=t(L)$
\begin{equation}\label{q:t}
       D_L=t^2D_K,\qquad
        p\nmid t\Longleftrightarrow \eta|_{I_p}=0
          \Longleftrightarrow I_p\text{ fixes a letter}.
\end{equation}
Here $I_p$ is inertia and restriction is in cohomology. Indeed,
by Shapiro's lemma on the inertia orbits the middle condition says
that $E/K$ is unramified above $p$, and a fixed letter is precisely
an origin on which the restricted cocycle vanishes.
In the absence of a fixed letter the orbits have sizes $4$ or
$2,2$. As these sizes are the ramification indices, with repetitions
according to residue degree, $p$ is overramified precisely when
$p\mid t$. For the local correspondence when $p\nmid t$,
see also~\cite[Theorem~2.22 and Remark~2.23]{bhs}. In particular,
\[
                              w(L)=2^{\omega(t)},
\]
where $\omega(t)$ counts the distinct prime divisors of $t$.

\subsection{The obstruction and the local subgroups}

Write $W$ for the space of $\F_2$-valued functions on the four letters and
$W_0$ for the functions of sum zero. The latter are precisely the affine
functions $v\mapsto[b,v]+r$, since these have sum zero and form
a space of dimension three. The filtration of $W$ by the constants
and $W_0$ was used by Tsimerman~\cite[proof of Lemma~6.1]{ts}
and Klys~\cite[\S3.2]{klys} to compare the $2$-torsion in the ordinary
class groups of $L$ and $K$. We shall use the two exact sequences
\begin{equation}\label{q:seq}
     0\longrightarrow\F_2\longrightarrow W_0
                  \xrightarrow{\pi}V\longrightarrow0,\qquad
     0\longrightarrow W_0\longrightarrow W
                 \xrightarrow{\Sigma}\F_2\longrightarrow0 .
\end{equation}
Here $\pi$ takes the coefficient $b$, and $\Sigma$ is summation.
By Shapiro's lemma $H^1(\Q,W)=\sq(L)$, and the map induced by
$\Sigma$ is the norm. The same applies over completions. The boundary of $1$ in the second
sequence projects to $\eta$ in the first, as is seen by lifting $1$ to the
characteristic function of the origin.

We can now describe the products in the introduction. Lift a
squareclass $\xi$ of square norm in $L$ to $H^1(\Q,W_0)$, and
denote its projection by $\beta$. On an edge $ij$ of direction
$v$, the sum of the values of the affine function $[b,\cdot]+r$
at the two ends is $[b,v]$, the coordinate of $b$ corresponding
to the partition through $ij$. On the stabilizer of this unordered
edge the sum of the two Kummer cocycle values gives the action on
$\sqrt{\xi_i}\sqrt{\xi_j}$. Thus the restriction of $\beta$ to
$E$ is precisely the class given by the products $\xi_i\xi_j$.
Changing the lift adds $\eta$ to $\beta$.

Conversely, for a class $\beta\in H^1(k,V)$ over
$k=\Q$ or one of its completions, the obstruction to lifting in the first
sequence is
\begin{equation}\label{q:cup}
  [\eta\cup\beta]\in H^2(k,\F_2)=\operatorname{Br}(k)[2].
\end{equation}
Indeed if $b(g)$ represents $\beta$, the cocycle condition on the constant term
of an affine lift has right side $[a(g),g b(h)]$. Under the permutation-module
description, \eqref{q:cup} is the corestriction of the quaternion symbol
$(\eta,\beta)$ from the cubic algebra. This follows from the projection formula
for the sum on the permutation module, since the pairing is its coordinatewise
product followed by that sum. In particular at a place $v$ the obstruction
vanishes exactly when the product of Hilbert symbols on the field factors of
$K_v$ equals one.

At a finite prime put $A=K_p=K\otimes\Qp$ and $B=L_p$. Write $C(A)$ and $C(B)$ for the groups
of unramified squareclasses of square norm. We allow split factors. Define
\begin{align}
 \calH_p(\eta)&=\{\xi\in H^1(\Qp,W_0):
                      \xi\text{ maps into }C(B)\text{ in }\sq(B)\},\notag\\
 \calB_p(\eta)&=\pi\calH_p(\eta)\ \subset H^1(\Qp,V).\label{q:localB}
\end{align}
The group $\calB_p(\eta)$ contains the restriction of $\eta$,
since it contains the projection of the boundary of $1$. It is
important here to impose unramifiedness on the image in $H^1(\Qp,W)$.
A lift to $H^1(\Qp,W_0)$ need not itself be unramified.

Let $R_p(B)$ be the group of quadratic characters of $\Qp$ whose restrictions
to every factor of $B$ are unramified, modulo the two unramified characters of
$\Qp$. Put $|R_p(B)|=2^{r_p}$. A character here may be trivial. The group
$R_p(B)$ can be viewed as a group of characters of $\Z_p^\times$. Write
\[
     j=\#\{\text{factors of }A\},\quad g=\#\{\text{factors of }B\},
   \qquad \delta_p=\ind_{p\nmid t}.
\]

\begin{prop}\label{q:dimension}
We have
\begin{equation}\label{q:dim}
       |\calB_p(\eta)|=2^{j-\delta_p-r_p},
          \qquad 2^{r_p}\frac{|\calB_p(\eta)|}{|C(A)|}=2^{1-\delta_p}.
\end{equation}
If $p\nmid t$, then $R_p(B)$ is trivial and $\calB_p(\eta)=C(A)$.
\end{prop}
\begin{proof}
Let $\lambda=1$ if every field factor of $B$ has even degree over $\Qp$, and
zero otherwise. On $W^{G_{\Qp}}$ the sum has rank $1-\lambda$. Thus $\dim
W_0^{G_{\Qp}}=g-1+\lambda$. Similarly $\dim V^{G_{\Qp}}=j-1$.

On the unramified characters of $B$ the norm imposes the condition $\sum_i e_i
x_i=0$, where $e_i$ is the ramification index of the $i$th factor and
$x_i$ is the value of the character on a uniformizer of that factor, in
additive notation (cf.~\cite[discussion following (9)]{bhs}).
Indeed the character of the norm is evaluated by restriction along
$\Qp^\times\to B^\times$. Hence
$|C(B)|=2^{g-\delta_p}$ and $|C(A)|=2^{j-1}$. Each element of $C(B)$ has
$2^\lambda$ lifts by the second sequence of \eqref{q:seq}. Consequently
$|\calH_p(\eta)|=2^{g-\delta_p+\lambda}$.

The kernel of the map to $\calB_p(\eta)$ is the image of the $2^{1+r_p}$
rational local characters whose pullbacks are unramified. The kernel on these
characters is the image of the boundary from $V^{G_{\Qp}}$ in
the first sequence of~\eqref{q:seq}, since every character in this
image restricts trivially to $B$. Its dimension is therefore
$(j-1)-(g-2+\lambda)=j+1-g-\lambda$. Division gives~\eqref{q:dim}. If $p\nmid t$, the inertia-fixed letter gives an
unramified factor of $B$, so $r_p=0$. Both sequences split over inertia, by
evaluation at the letter and its characteristic function. This gives the
inclusion $\calB_p(\eta)\subset C(A)$ and equality follows from \eqref{q:dim}.
\end{proof}

\subsection{The global characters}

The quadratic extensions of $L$ arising from rational characters
are precisely those in the genus field of $L$, where we allow
ramification at infinity (cf.~\cite[Ch.~IV]{ishida}). Indeed, since $L\cap\Q^{\rm ab}=\Q$, every quadratic extension
of $L$ in $L\Q^{\rm ab}$ is obtained by adjoining the square root
of a rational number. Restriction to inertia gives
\begin{equation}\label{q:G}
                    G(L)\simeq \prod_p R_p(L_p).
\end{equation}
Indeed, prescribe a quadratic character of $\Z_p^\times$ at each prime,
trivial for all but finitely many $p$. Their product, composed with the
cyclotomic character, has the prescribed inertia restrictions. It is unique
since $\Q$ has no nontrivial quadratic extension unramified at all finite
primes. Its value on complex conjugation is the product of the prescribed
characters evaluated at $-1$. Distinct rational squareclasses remain
distinct in $L$ since $L$ has no quadratic subfield. In particular, writing
\[
                  g_p=|R_p(L_p)|,\qquad
                    s_p=\sum_{\chi\in R_p(L_p)}\chi(-1),
\]
we have $|G(L)|=\prod_p g_p$. For $L$ having a real place,
\begin{equation}\label{q:Gsign}
                |G_0(L)|=\tfrac12\left(\prod_p g_p+\prod_p s_p\right).
\end{equation}
If $L$ is totally imaginary then $G_0(L)=G(L)$.

\begin{prop}\label{q:lifts}
The nonrational quadratic characters of the narrow class group of $L$ map onto
\[
     \big\{\beta\in H^1(\Q,V):\ \beta_p\in\calB_p(\eta)
            \text{ for every finite }p,\quad\beta\notin\langle\eta\rangle\big\}
             \big/\langle\eta\rangle .
\]
Each fibre is a principal homogeneous space for $G(L)$.
\end{prop}
\begin{proof}
The norm of an unramified character over $L$ is unramified at every finite
prime, by the same restriction to local units as above, and is thus trivial
over $\Q$. Therefore the character has a lift to
$H^1(\Q,W_0)$ by the second sequence of \eqref{q:seq}. There are two lifts, since the
invariant functions on the four letters are constant and hence
have sum zero. They project to $\beta$ and $\beta+\eta$. By the first sequence a projection in
$\langle\eta\rangle$ is equivalent to rationality.

Conversely, for any $\beta$ in the indicated set, \eqref{q:cup} vanishes at
every finite prime by \eqref{q:localB}. It vanishes at the real place by
reciprocity and therefore vanishes globally. Choose a lift to $H^1(\Q,W_0)$. At
each $p$ it differs from an element of $\calH_p(\eta)$ with the same projection
by the image of a rational local character. At all but finitely many primes the
lift is already unramified. Choose a global rational character with the finite
inertia restrictions of these corrections and subtract it. This yields a
quadratic character of $L$ unramified at every finite prime. Two solutions over the same
coset differ precisely by a rational character in $G(L)$.
\end{proof}

We can now verify the assertion in the introduction for $t=1$.
Every quadratic character of $\Cl^+(K)$ has square norm, since its
norm is unramified at every finite prime of $\Q$. By~\eqref{q:t},
the $h_2^+(K)-1$ nontrivial such characters give precisely the
fields $L$ of the same discriminant as $K$. For each such $L$,
Proposition~\ref{q:dimension} gives $\calB_p(\eta)=C(K_p)$ at
every prime, and $G(L)$ is trivial. Thus the characters in
Proposition~\ref{q:lifts}, together with the trivial character,
are parametrized by the quadratic characters of $\Cl^+(K)$ modulo
$\langle\eta\rangle$. In particular $h_2^+(L)=h_2^+(K)/2$.

For general $t$ we need uniform bounds for both multiplicities.
By~\eqref{q:t} and Proposition~\ref{q:dimension}, both $\eta$ and
$\beta$ have even valuation outside the primes of $K$ above $t$.
There are at most $2^{3\omega(t)}$ choices for the valuation
parities above $t$. Once these are fixed, the quotient of any two
possible classes has even valuation everywhere. There are
$|\OO_K^\times/\OO_K^{\times2}|h_2(K)$ squareclasses of even
valuation, since the map $\gamma\mapsto[\mathfrak a]$, where
$(\gamma)=\mathfrak a^2$, maps them onto $\Cl(K)[2]$ with kernel
the unit squareclasses (see~\cite[(6)]{kla} with $S=\varnothing$).
Now $|G(L)|$ is a product of bounded factors over $p\mid t$.
Thus, by Proposition~\ref{q:lifts}, for some absolute $A$ we have
\begin{equation}\label{eq:tailbound}
  \#\{L\text{ with given }K,t\}\ll A^{\omega(t)}h_2^+(K),\qquad
  h_2^+(L)\ll A^{\omega(t)}h_2^+(K).
\end{equation}

The first estimate also follows from Kl\"uners~\cite[Lemma~3]{klueners}.
Indeed, at $p\nmid t$ inertia fixes a letter and hence intersects
the group of translations trivially. Thus the normal closure of
$L$ is unramified over that of $K$ at all finite primes away from $t$.

It remains to describe the real conditions. We have
$H^1(\R,V)=0$ for a complex cubic field. For a totally real cubic
field the elements of $H^1(\R,V)$ are the four triples of signs of product one. The pairing
\eqref{q:cup} is nonzero precisely for distinct nonidentity triples. Such
triples cannot occur together for a pair in Proposition~\ref{q:lifts}. If
$\eta$ is trivial at infinity, then $L$ has a real place. In this case
the character of $L$ has all real components equal if and only if $\beta$
is trivial at infinity. For
a totally real $K$ this is immediate from \eqref{q:seq} with trivial real
action. For a complex $K$ the norm condition forces equality of the two real
components of the character of $L$. If $\eta$ is nontrivial at infinity then
$L$ is totally imaginary and $\beta$ may have either the identity sign pattern
or the pattern of $\eta$.

\section{Pairs with prescribed ramification}\label{q:pairs}

We are thus led to the problem of counting independent pairs
$(\eta,\beta)$ of quadratic characters of a cubic field $K$
as $K$ varies. For this purpose, it will be convenient to allow
somewhat more general local conditions than those arising in
Section~\ref{q:lift}. In this section, we state the requisite
counting theorem, whose proof occupies
Sections~\ref{q:glue}--\ref{q:count}.

We will also see that the product of Hilbert symbols that
arise in the lifting problem has a natural geometric
interpretation. Its being equal to one is precisely the condition
that a certain six-dimensional quadratic space attached to
the pair be split, so that it may be identified with the space
of alternating forms in four variables. It is this identification
that enables us to parametrize the pairs by integral orbits.

\subsection{The counting assertion}\label{q:assertion}

The pair count of~\cite[\bsspage{3}{Theorem~1.4}]{cm} and its local refinement
\cite[\bsspage{69}{Theorem~18.1}]{cm} concern characters unramified at all finite
places. We now state the extension we shall need. Let $\SPl$ be
a fixed finite set of rational primes containing $2$. For a non-Galois cubic field $K$ of
signature $(r,s)$ put $a_\infty=2^{-(r+s-1)}$. We
count ordered pairs of independent elements $\eta,\beta\in H^1(\Q,V)$,
i.e., distinct nontrivial squareclasses of $K$ of square norm, both
unramified at the finite primes outside $\SPl$. At $p\in\SPl$ allow any
isomorphism-invariant collection $\calA_p$ of triples $(A,\eta_p,\beta_p)$,
where $A$ is a cubic \'etale $\Qp$-algebra and the two squareclasses in $A$ have square norm
and satisfy
\begin{equation}\label{q:symbol}
                      \prod_{H\text{ factor of }A}(\eta_H,\beta_H)_H=1.
\end{equation}
At the real place allow any invariant collection $\calA_\infty$ of pairs of
sign patterns satisfying the analogous condition. Both patterns have product of
signs one. We count the patterns in a fixed ordering of the embeddings,
without identifying permutations. Thus for totally real $K$ the largest possible value of
$|\calA_\infty|$ is ten, and for complex $K$ it is one.

\begin{thm}\label{q:pair}
The average number of these pairs per cubic field of the indicated signature,
ordered by absolute discriminant, is
\begin{equation}\label{q:pairmass}
        2a_\infty^2\,|\calA_\infty|\,
           \prod_{p\in\SPl}
             \sum_{[A:\Qp]=3}\nu_p(A)
               \frac{\#\{(\eta_p,\beta_p):(A,\eta_p,\beta_p)\in\calA_p\}}
                                     {|C(A)|^2},
\end{equation}
where the sum is over isomorphism classes of cubic \'etale
$\Qp$-algebras, the pairs in each $A$ are counted individually, and
\[
           \nu_p(A)=\frac{|\disc A|_p}{|\aut A|(1+p^{-1}+p^{-2})}.
\]
\end{thm}

Thus independence is required only globally. For a fixed $A$ every
allowed pair has the same weight, whether or not either class is
ramified. In particular, the denominator in~\eqref{q:pairmass} is
always the square of the number of \emph{unramified} classes of
square norm. If we allow all such unramified pairs, the factor
at $p$ is one, by the cubic mass formula~\cite[Proposition~2.3]{mass}.

It suffices to prove the assertion with $\eta$ trivial at infinity. Indeed the
changes of basis interchanging the two classes and replacing one by their
product preserve independence and \eqref{q:symbol}. For the latter assertion
the pairing of a norm-square class $\gamma$ with itself is the symbol of
$\gamma$ with $-1$, which is trivial by compatibility with the norm. For each
admissible pair of sign patterns at least one of $\eta,\beta,\eta\beta$
is trivial at infinity.
We partition the patterns according to which combination to use
and make the corresponding changes at all places, as in~\cite[\bsspage{75}{\S18.7}]{cm}. In proving the theorem we may also fix the
local algebras and one orbit of pairs at every $p\in\SPl$, adding the results
afterwards. In Sections~\ref{q:glue}--\ref{q:count} we make
these reductions, and $L$ denotes the quartic field attached to
the first class \emph{after} the change of basis.

\subsection{A splitting criterion}

We first explain the local role of \eqref{q:symbol}. Over $k=\Q_p$ put $A=K_p$,
choose $\alpha$ in the class of $\eta$ generating $A$, and let $\ell:A\to k$ be
any nonzero functional annihilating $1,\alpha$. Consider the space $A\oplus A$
with pairing
\begin{equation}\label{q:form}
      -2\ell(\beta vv')+2\ell(\alpha\beta ww').
\end{equation}
The pairing is nondegenerate. Indeed $\ell$ has nonzero coefficient on every
geometric factor by interpolation in $1,\alpha,\alpha^2$.

\begin{lemma}\label{q:split}
The space \eqref{q:form} is split if and only if \eqref{q:symbol} holds.
\end{lemma}
\begin{proof}
For $\beta=1$ the two forms $v\mapsto\ell(v^2)$ and
$w\mapsto\ell(\alpha w^2)$ both represent zero at $1$.
Their determinants agree modulo squares, since $\Nm\alpha$ is a
square. They are therefore isometric, so that~\eqref{q:form} is split.

For each field factor $H$ of $A$, the change in the Witt class
on inserting $\beta$ is the transfer by $2\ell|_H$ of
\[
 \langle-\beta_H,\alpha_H\beta_H\rangle-\langle-1,\alpha_H\rangle
       =\langle1,-\alpha_H\rangle\otimes\langle1,-\beta_H\rangle .
\]
The form on the right is the norm form of the quaternion algebra
$(\alpha_H,\beta_H)$. It is hyperbolic if the Hilbert symbol is $1$, and anisotropic
if the symbol is $-1$. By Milnor's transfer theorem~\cite[Theorem~2.3]{milnor}
(see also~\cite[Definition~3.1 and Theorem~3.4]{scharlau}), the
transfer in the latter case has the Witt class of the unique
anisotropic quaternary form over $k$, even when $p=2$. This class
has order two, since the form is isometric to its negative. Thus
the sum over $H$ vanishes precisely when an even number of the
Hilbert symbols are $-1$, as desired.
\end{proof}

For a pair with $\eta$ trivial at infinity the space \eqref{q:form} over $\R$
has signature $(3,3)$, since $\alpha$ is a square in $K_\R$. At primes away
from $\SPl$, two unramified quadratic squareclasses have trivial Hilbert
symbol. Thus, after the reduction of Section~\ref{q:assertion}, the space attached to
each global pair in Theorem~\ref{q:pair} is split everywhere.

\section{The integral orbits at the exceptional primes}\label{q:glue}

We now parametrize the pairs of Theorem~\ref{q:pair} with a mark
on each class. We first describe the two ternary lattices that
we wish to glue. The effect of ramification can already be seen
in the ideal attached to a single character. Write $O=\OO_K$ and, for any of our
squareclasses $\gamma$, define $J_\gamma$ by
\begin{equation}\label{q:Js}
     \gamma J_\gamma^2=\mathfrak a_\gamma,\qquad
     \mathfrak a_\gamma\subset O\text{ squarefree},\qquad
                    \Nm\mathfrak a_\gamma=t_\gamma^2 .
\end{equation}
For the unramified classes of~\cite[\bsspage{8}{Theorem~2.1}]{cm} the ideal on
the right is $O$. In general it records the parities of the valuations
of $\gamma$. We take $t_\gamma>0$.
It is an integer since the norm of the class is a square. Here and below
we choose representatives for the squareclasses. Replacing $\gamma$
by $\gamma z^2$ replaces $J_\gamma$ by $z^{-1}J_\gamma$ and leaves
$\mathfrak a_\gamma$ unchanged. All the $\mathfrak a_\gamma$
here are supported over $\SPl$, and $t_\gamma$ is fixed by the local data. It
need not equal the $t$ of \eqref{q:t}.

\subsection{The two marked elements}

Choose $x\in J_\eta$ and $y\in J_\beta$ up to sign, each primitive,
i.e., lying outside $pJ_\eta$ and $pJ_\beta$, respectively, for
every rational prime $p$. These are our two marks. Put
\[
 \alpha=\eta x^2,\qquad
 \alpha=u+m\omega,\qquad
 a=[O:\Z[\omega]]=b^2 a_0,\qquad a_0\text{ squarefree}.
\]
Here $m>0$ is the content of $\alpha$ modulo scalars, $\omega$ is primitive
modulo scalars and $b>0$. The element $\alpha$ generates $K$ since its squareclass is
nontrivial of square norm. The functional $\ell$ is normalized by
\[
                  \ell(1)=\ell(\alpha)=0,\qquad
                     \ell(\alpha^2)=m^2 b^2a_0 .
\]
The ideal $\gq$ defined by $\gq^{-1}=\{x:\ell(xO)\subset\Z\}$ has
$O/\gq\simeq\Z/a\Z$ by~\cite[\bsspage{9}{(2.4)}]{cm}. Write $\gq=\gb^2\gr$ with $\gr$
squarefree. Since $O/\gq$ is cyclic, the ideals $\gb$ and $\gr$
have norms $b$ and $a_0$, respectively. In the two summands
of~\eqref{q:form} consider
the lattices
\[
       \Lambda_1=\gb^{-1}J_\beta,\qquad \Lambda_2=\gb^{-1}J_{\alpha\beta}.
\]
Write $P,P'$ for the respective pairings $-2\ell(\beta vv')$ and
$-2\ell(\alpha\beta ww')$, so that \eqref{q:form} is $P\perp(-P')$.
Their matrices have even entries and
\begin{equation}\label{q:det}
    \det(P|\Lambda_1)=8a_0t_\beta^2,\qquad
                   \det(P'|\Lambda_2)=8a_0t_{\alpha\beta}^2 .
\end{equation}
Indeed the determinant of the untwisted pairing on $O$ is $8a$, and the change
is given by \eqref{q:Js} and the enlargement by $\gb^{-1}$. Put
\[
               A_0=a_0t_\beta^2,\qquad \Pi=8A_0,\qquad
               B_0(v,w)=(\alpha w,v).
\]
The operator $B_0$ is skew and preserves $\Lambda_1\oplus \Lambda_2$. This follows prime by prime from
\[
        J_\alpha J_\beta\subset J_{\alpha\beta}
                      \subset\alpha^{-1}J_\beta,\qquad O\subset J_\alpha,
\]
using $\alpha$ integral. Write $y=q l$ with $q>0$ and $l$ primitive in $\Lambda_1$. As in
\cite[\bsspage{9}{(2.9)}]{cm}, $q$ is the order of $l$ in $\Lambda_1/J_\beta$ and divides $b$.

\subsection{Gluing the two lattices}

Outside $\SPl$ we have $J_{\alpha\beta}=J_\alpha J_\beta$ locally,
and the two determinants in~\eqref{q:det} differ by a unit square.
We use the unimodular extensions of $\Lambda_1\oplus\Lambda_2$
given by~\cite[\bsspage{11}{Proposition~2.3}]{cm}. At the remaining primes even
the valuations of the two determinants may differ. We therefore
require only the first lattice to occur as a primitive sublattice.

At $p\in\SPl$ put $A=K_p$ and use the same letters
$\Lambda_1,\Lambda_2$ for the local lattices. For a constant $N$ depending only
on $\SPl$, let $\calL_p$ be the set
of all even unimodular lattices $\Lambda$ for $P\perp(-P')$ such that
\begin{equation}\label{q:bounded}
  \Lambda\cap(A\oplus0)=\Lambda_1,\qquad
  p^N(\Lambda_1\oplus \Lambda_2)\subset\Lambda\subset p^{-N}(\Lambda_1\oplus \Lambda_2).
\end{equation}
Here we identify $\Lambda_1$ with its copy in the first summand.
The second lattice $\Lambda_2$ serves only as a reference. The actual
orthogonal complement is $\Lambda\cap(0\oplus A)$ and need not
coincide with $\Lambda_2$.

\begin{lemma}\label{q:sandwich}
For a sufficiently large fixed $N$ the set $\calL_p$ is nonempty and of bounded
size at every $p\in\SPl$. This holds also for the local data of
Theorem~\ref{q:pair}, with the normalization of $\ell$ by a unit multiple of
the primitive functional.
\end{lemma}
\begin{proof}
By Lemma~\ref{q:split} the two rational ternary spaces $(A,P)$ and $(A,P')$ are
isometric. In integral bases of $\Lambda_1,\Lambda_2$ both Gram matrices have integral entries
and determinants of bounded valuation by \eqref{q:det}. There is an isometry
carrying $\Lambda_1$ to a lattice $\Lambda_3$ between $p^{N_1}\Lambda_2$ and $p^{-N_1}\Lambda_2$ for a
fixed $N_1$. To see the uniformity, on this compact set of matrices integral
equivalence is locally constant. Indeed for close symmetric matrices $H,H'$ the
matrix $H^{-1}H'$ has an integral square root near the identity by the binomial
series, self-adjoint for $H$. It is an integral isometry from $H'$ to $H$. This
works also at $2$ on taking sufficiently small neighborhoods. There are only
finitely many integral equivalence classes, so one can fix a rational isometry
for each isometric pair of representatives.

Now glue $\Lambda_1$ and $\Lambda_3$ by the isometry of their discriminant groups so
obtained. The inverse image of its graph in $\Lambda_1^\vee\oplus (\Lambda_3)^\vee$ is even
and unimodular and contains each lattice primitively. The determinant bounds
control the two dual lattices, giving \eqref{q:bounded}. The last two
inclusions of \eqref{q:bounded} also imply the bound on the number of choices.
\end{proof}

\subsection{The integral symmetric form}

Patching one choice of lattice at each prime gives an even unimodular lattice
in~\eqref{q:form}. As in~\cite[\bsspage{11}{Proposition~2.3(i)}]{cm}, this
lattice is isometric to
$U=\Wdg^2\Z^4$ with its wedge pairing. Indeed the rational space is split by
Hasse--Minkowski, and a primitive maximal isotropic lattice extends to a
hyperbolic basis. In $U$ take a basis $\mathbf u=(u_1,u_2,u_3)$ of the image of $\Lambda_1$
beginning with $u_1=l$. We denote the alternating four by four matrices by the same
letters as the two-vectors. With $*$ the identification by the wedge pairing,
put
\[
 A=(*u_1)u_2(*u_3)-(*u_3)u_2(*u_1),\qquad
 D=u_1(*u_2)u_3-u_3(*u_2)u_1 .
\]
By~\cite[\bsspage{13}{Proposition~3.1}]{cm} we have
\[
       AD=4A_0 I_4,\qquad
       \det A=\det D=16 A_0^2.
\]
Both $A$ and $D$ have even entries since the pairings on $\Lambda_1$ are even. For symmetric $S$ set
\begin{equation}\label{q:T}
         T=SA/4,\qquad t_0=\Tr(T)/2,\qquad
         T_0=T-(t_0/2)I_4,\qquad B=T_0^{(2)},
\end{equation}
where the superscript denotes the Lie algebra action on two-vectors. By the same proposition, this identifies symmetric matrices modulo
the line of $D$ with the skew operators interchanging the summands.

There is an integer $d>0$ supported on $\SPl$, fixed throughout the count, such that we can take
\begin{equation}\label{q:B}
   B=d B_0,\qquad \alpha_*=B^2|_{\Lambda_1\otimes\Q}=d^2\alpha
\end{equation}
with $S$ integral at every prime in $\SPl$, for \emph{every} choice in
\eqref{q:bounded} and either determinant of the embedding. Indeed in a basis of
$\Lambda$ the operator $B_0$ has denominator at most $p^{2N}$ by
\eqref{q:bounded}. The inverse of the Lie algebra isomorphism to the traceless
four by four matrices has fixed denominators in a hyperbolic basis. Since
$v_p(A_0)$ is bounded by \eqref{q:det}, we can take $d$ to make $T_0$ integral
and
\[
                        S=(T_0+\lambda I_4)D/A_0
\]
integral for $\lambda=0$ at these primes. Outside $\SPl$, $d,t_\beta$ are
units. Thus the choice of which gluings allow integral $S$ is the one in
\cite[\bsspage{14}{Proposition~3.2}]{cm}. For each choice of the determinant of the embedding, the
number of allowable gluings at $p\notin\SPl$ is
\[
       d_p=\begin{cases}
       2,&p\mid a_0,\quad J_{\alpha,p}^{-1}\subset p\gp^{-1},\\
       1,&\text{otherwise},
        \end{cases}
\]
where $\gp$ is the prime of $\gq$ above $p$ when $p\mid a_0$. Scaling the skew
operator by a unit and the denominator $a_0$ by $t_\beta^2$ does not change
this integrality test. The local choices can be made independently for a
prescribed determinant. Any two identifications with the split lattice of this
determinant differ by an integral special orthogonal transformation, which
preserves the test. The scalar $\lambda$ may now be chosen globally by the
Chinese remainder theorem. One can require $T$ integral as well, by taking the
displayed choice at $\SPl$ and using the integrality of $T_0$ at odd primes
away from $\SPl$.

\subsection{Weights and reconstruction}

As in~\cite[\bsspage{8}{Theorem~2.1}]{cm}, we take orbits under the
action of $\SO(U)(\Z)$ given in~\cite[\bsspage{16}{(3.10)}]{cm}, the
determinant-one changes of basis of $\Lambda_1$ fixing the first column, and
translations of $S$ by $\Z D$. For $p\in\SPl$ put
\[
   k_p=p^{v_p(\cont D)},\qquad
   \omega_p=\frac{2^{\ind_{p=2}}}{|\calL_p|\, k_p}.
\]
Here $\cont D$ is the greatest common divisor of the entries. Away from $\SPl$
put $\omega_p=1/d_p$. All these weights are at most one. The valuations
defining $k_p$ are bounded by the determinant formula, and $D$ is primitive
outside $\SPl$ since $\ordp\det D=2\ordp a_0\le2$ there.

\begin{prop}\label{q:weight}
Fix a pair $(\eta,\beta)$ as in Theorem~\ref{q:pair} with $\eta$
trivial at infinity, and a primitive mark on each class up to sign.
The integral orbits corresponding to these data have total weight
four if each is assigned weight
\begin{equation}\label{q:orbwt}
                              \frac12\prod_p\omega_p.
\end{equation}
Conversely, one recognizes the integral quadruples
$(\mathbf u,S)$ arising in this way by the following tests.
The columns of $\mathbf u$ must span a primitive lattice $M$
of rank three with Gram determinant $\Pi>0$. Put
$\alpha=(B/d)^2|_{M\otimes\Q}$. We require $\alpha$ to be integral
and $K=\Q[\alpha]$ to be a non-Galois cubic field. In a
$K$-coordinate on $M\otimes\Q$ write
$P(v,w)=-2\ell(\beta vw)$. We require the classes of $\alpha,\beta$
to be independent and to satisfy the local conditions of
Theorem~\ref{q:pair}, with $\alpha$ positive at every real place.
We require $1$ primitive in $J_\alpha$, $\Pi=8a_0t_\beta^2$,
and $M=\Lambda_1$. Identify the second summand with $K$ by
the map $B/d$ from the first. The full lattice must then satisfy
\eqref{q:bounded} at $\SPl$ and the gluing conditions
of~\cite[\bsspage{11}{Proposition~2.3(ii)}]{cm} elsewhere.
\end{prop}
\begin{proof}
As in~\cite[\bsspage{16}{\S3.5}]{cm}, self-adjointness of $\alpha$
gives $P(v,w)=P(1,vw)$. Nondegeneracy of $\ell(vw)$ therefore
determines $\beta$ uniquely in the chosen coordinate. Changing
this coordinate multiplies $\beta$ by a square. Skew symmetry
determines the pairing on the second summand. We recover the
marks as $1\in J_\alpha$ and $y=ql$, where $l$ is the first
column and $q$ its order modulo $J_\beta$. Thus the tests
recover precisely the desired data.

Locally we use a cubic \'etale algebra and postpone the tests for
a non-Galois field and for independence to Section~\ref{q:count}.
At $p$ we modify the normalization of~\cite[\bsspage{16}{(3.9)}]{cm}.
Take $a_0=\Pi/(8t_\beta^2)$ and
$m,b$ of the prescribed valuations in the normalization of $\ell$.
Compute the content of $\alpha$ modulo scalars and require its
valuation to be $\ordp m$. For $\omega$ obtained on dividing out
this content, require
\[
 \ordp[O_p:\Zp[\omega]]=2\ordp b+\ordp a_0,\qquad \ordp a_0\in\{0,1\},
\]
where $O_p$ is the maximal order of the recovered cubic algebra. Changing the choices of
units in $m,b$ scales the functional by a unit square, absorbed by a change of
cubic coordinate. The same applies to the unit of $t_\beta$ in the local
prescription. Agreement at all places and the positivity of $\Pi$ impose the
asserted global equality.

Fix a representative of $\beta$ and one sign of $y$. For either determinant of
the embedding and each orientation of the first lattice with specified first
column, there are $\prod_{p\notin\SPl}d_p$ choices at the good primes, and
$\prod_{p\in\SPl}|\calL_p|$ choices at the others. For each resulting lattice
and embedding the number of choices of $S$ modulo $\Z D$ is
$\prod_{p\in\SPl}k_p$. Indeed the integral points on its translation line
differ by integral multiples of $D/\cont D$. The values of $k_p$ may depend on
the choices, which is why their reciprocals are inserted before summing. There
are no further identifications. The first summand of an isometry preserving the
recovered data is determined up to multiplication by a square root of one in
$K$, and the fixed sign of $y$ determines it uniquely. The image of the other
summand is then determined by $B/d$. The marked generator $\alpha$ admits no
nontrivial field automorphism. Summing \eqref{q:orbwt} therefore gives
$2\cdot2\cdot2/2=4$, the number of ways of restoring the signs
of the two marks.
\end{proof}

\subsection{From quadruples to frames}\label{q:frames}

We recall how to count these orbits by means of orthogonal
frames. We may restrict to first columns $l$ of nonzero Pfaffian,
since the test on the marks in Section~\ref{q:count} vanishes
when the determinant in~\eqref{q:pf} is zero. Write
$W_l=U/\Z l$. Since $D$ is alternating and trilinear, it gives
a map $\phi_l\colon\Wdg^2 W_l\to\operatorname{Sym}^2\Z^4$ taking
$v\wedge w$ to $D(l,v,w)$. This map is invertible over $\Q$
by~\cite[\bsspage{18}{Lemma~4.1}]{cm}. Thus $S$ determines a skew map
$\mathcal Z_l=\phi_l^{-1}(S)$ from $W_l^*$ to $W_l$ over $\Q$.

Let $M$ be the image of $\Lambda_1$ in $U$, and identify
$W_l^*$ with $l^\perp$ by the wedge pairing. The graph of $\mathcal Z_l$ on $M^\perp$ is
a totally isotropic lattice $\mathcal E$ of rank three in
\[
 \Gamma_\zeta=\{(v+\mathcal Z_l\xi,\xi):v\in W_l,\ \xi\in W_l^*\},
       \qquad \zeta=\mathcal Z_l\bmod\Wdg^2 W_l,
\]
with quadratic form $(a,\xi)\mapsto\xi(a)$. Adding $D$ to $S$
adds a generator of $\Wdg^2(M/\Z l)$ to $\mathcal Z_l$, and so leaves
both the graph and $\zeta$ unchanged. Conversely, these data
recover $M$ and $S\bmod\Z D$, by~\cite[\bsspage{19}{Proposition~4.2}]{cm}.
In particular, the construction retains the different translation
classes when $D$ is imprimitive.

For the count we allow all primitive $l$ of nonzero Pfaffian,
all residues $\zeta$ arising from integral symmetric $S$, and
all hyperbolic bases $F$ of $\Gamma_\zeta$ of determinant one.
We call $(l,F)$ a \emph{full frame} and write $\Xi$ for the
projections of the first three columns of $F$ to $W_l^*$.
We retain both real components (see~\cite[\bsspage{45}{\S12.2}]{cm}).

Given a quadruple, the orientation of $M/\Z l$ orients its
annihilator $M^\perp$ in $W_l^*$, and hence $\mathcal E$. We take
as $F$ any extension of an oriented basis of $\mathcal E$.
We allow $\SO(U)(\Z)$ to act on $l$ and hence on the quotient
and its dual, and allow
integral changes of hyperbolic basis of determinant one preserving
the exterior product of the first three columns.
By~\cite[\bsspage{50}{Lemma~13.1}]{cm},
the orbits of frames for which $\Xi$ has rank three modulo every
prime correspond precisely to the orbits of quadruples with
$M$ primitive and the given Pfaffian.

\section{The change in the measures}\label{q:volume}

Put $H_0=d^9t_\eta/t_\beta^2$. We shall see that the changes
made in Section~\ref{q:glue} multiply the finite measures
of~\cite[\bsspage{22}{(5.6)}]{cm} by $|H_0|_p$ and the real measure
of~\cite[\bsspage{24}{(5.8)}]{cm} by $H_0$. These factors cancel by the product
formula.

\subsection{The finite places}

Give $J_{\eta,p},J_{\beta,p}$ volume one in their respective cubic coordinates.
Use the measure on triples of alternating matrices and one symmetric matrix
giving integral coordinates volume one. At an accepted local point, write $j$
for the number of field factors of the cubic algebra $K_p$. As in
\cite[\bsspage{21}{(5.3)--(5.4)}]{cm}, let $v_{1,p}$ be the volume of $\SO(U)(\Z_p)$, and
$v_{0,p}$ that of the stabilizer of the first column in $\SL_3(\Z_p)$, in the
indicated differential forms.

\begin{prop}\label{q:jac}
The pushforward of the local coordinate measure with weight $\omega_p$ to the
two primitive marks and the contents, for a fixed cubic algebra $K_p$, is
\begin{multline}\label{q:measure}
   |2^{16}|_p\,2^{\ind_{p=2}}v_{1,p}v_{0,p}(1-p^{-1})
                        \frac{|\disc K_p|_p}{|\aut K_p|}\\
      {}\times\frac1{2^{2j-2}}
            \sum_{\eta_p,\beta_p}
           |H_0|_p\,|mb/q|_p^3\,dx\,dy .
\end{multline}
The sum is over the specified classes, including their conjugates.
Outside $\SPl$ we take both classes unramified and of square norm.
For prescribed valuations of $m,b,q$, each summand is restricted
to the primitive $x,y$ giving these valuations. Indeed $\eta x^2$
determines $m,b$ locally up to units, and $q$ is the content of
$y$ in $\Lambda_1$. We fix its unit part for each valuation.
The identity holds for functions invariant under identifications of
the algebra and choices of square roots in its factors.
\end{prop}
\begin{proof}
First hold $\Pi,\alpha,\beta$ fixed, and temporarily allow every basis of the
first summand of Gram determinant $\Pi$. To see that such a
basis exists, complete $1,\omega$ to a basis $1,\omega,\theta$ of
$O_p$. Let $a'$ be the coefficient of $\theta$ in $\omega^2$, and
put $u=\ell(\theta)$. We have $a'u=b^2a_0$, so $u$ is a unit.
The determinant of $-2\ell(vv')$ on $O_p$ is $8a'u^3=8b^2a_0u^2$.
Twisting by $\beta$ and passing to $\gb^{-1}J_\beta$ multiplies
this by $(t_\beta/b)^2$ times a unit square, by \eqref{q:Js}.
Thus the resulting determinant is $\Pi$ times a unit square, as
required.
For each of the two embedding determinants fix one orientation of the basis. Simultaneous
negation on both summands identifies the two orientations and preserves every
lattice. The remaining simultaneous signs on the field factors form the group
of order $2^{j-1}$ of square roots of one of norm one.

A simultaneous sign need not preserve an individual $\Lambda$ in
\eqref{q:bounded}, but it permutes the set $\calL_p$. It preserves the content
of $D$ when transporting a basis and the embedded lattice. Thus by
orbit-stabilizer the weighted sum over its orbits, with the reciprocal
stabilizer in the group integral, is computed by summing over \emph{all}
$\Lambda$ and dividing by $2^{j-1}$. For each $\Lambda$ the integral interval
along $S+r_0D$ has measure $k_p$ in $r_0$ for $p\in\SPl$. Multiplication by
$\omega_p$ and summation over $\Lambda$ give $2^{\ind_{p=2}}$. At other primes
the count of $d_p$ gluings is canceled by $\omega_p$. The two embedding
determinants and the $2^j$ choices of the square root coordinates for a fixed
$\alpha$ now give the factor $2/(2^{j-1}2^j)=2^{2-2j}$, as in~\cite[\bsspage{23}{proof of Proposition~5.2}]{cm}.

For the continuous variables the Jacobian of~\cite[\bsspage{20}{Proposition~5.1}]{cm} before these multiplicities is
\[
       |2^{19}|_p\,|\Pi|_p^{-2}|\operatorname{Van}(\alpha_*)|_p\,
              d\Pi\prod_i dx_{*,i}\,dr_0\,dg\,dh ,
\]
where $\operatorname{Van}(z)=\prod_{i<j}(z_i-z_j)$, $x_{*,i}$
are the conjugate coordinates of $d\sqrt\eta\,x$, and $dg,dh$ are the invariant
forms on $\SO(U),\SL_3$. The product of the three coordinate measures is $|d^3t_\eta|_p|\disc K_p|_p^{1/2}\,dx$ by \eqref{q:Js}. We have
\[
    |\operatorname{Van}(\alpha_*)|_p=|d^6 m^3 b^2 a_0|_p|\disc K_p|_p^{1/2},
      \qquad \frac{d\Pi}{|\Pi|_p^2}
        =|8t_\beta^2|_p^{-1}\frac{da_0}{|a_0|_p^2}.
\]
The first column in $dh$ contributes $|b/q^3|_p\,dy$, since the index of
$J_\beta$ in $\Lambda_1$ is the $p$-part of $b$. Integrating $da_0/|a_0|_p$ at the
required valuation gives $1-p^{-1}$. Division by the number $|\aut K_p|$ of
identifications with the cubic algebra proves \eqref{q:measure}.
\end{proof}

\subsection{The infinite place}

Let $X_1=\sqrt\eta\,x$ in embedding coordinates. Put
$Y_{1,i}=|\beta_i|^{1/2}y_i$ at a real place and $Y_{1,i}=\sqrt{\beta_i}\,y_i$
at a complex place. For $\beta$ with real sign pattern $\mathbf e$ we have
$\beta y^2=\mathbf e Y_1^2$, with the sign factor one on the complex
coordinates. Put
\begin{equation}\label{q:normalize}
    Z=D_K^{-1/6}t_\eta^{-1/3} X_1,\qquad
    Y=D_K^{-1/6}t_\beta^{-1/3} Y_1.
\end{equation}
Both normalized lattices have covolume one, using $2\,d\Re z\,d\Im z$
at a complex coordinate. As at the finite places, we integrate
functions invariant under the choices of square roots and orderings
of the embeddings.

For real data, prior to imposing any finite conditions, we use
$a_0=\Pi/(8t_\beta^2)>0$ and define
$D_K=|\operatorname{Van}(\alpha)|^2/(m^6b^4a_0^2)$. This agrees with the absolute
discriminant on the arithmetic orbits. We can now obtain the real
measure and apply the frame count by the same change of scale. On a given real frame, keep $m,b,q$ fixed and use a star for
the quantities obtained by the reconstruction
in~\cite[\bsspage{51}{(13.2)--(13.3)}]{cm}. In particular,
$\alpha_*=d^2\alpha$ and the index parameter there is $\Pi/8=A_0$.
Thus, in the same cubic coordinate on the first summand,
\[
  \ell_*=\frac{t_\beta^2}{d^4}\ell,\qquad
  \beta_*=\frac{d^4}{t_\beta^2}\beta .
\]
Indeed $\ell_*(\alpha_*^2)=m^2b^2A_0$, and the pairing on the
first summand has not changed. It follows that the discriminant
variable and the two normalized marks of~\cite[\bsspage{57}{(14.9)}]{cm} are
\begin{equation}\label{q:stars}
 \begin{gathered}
 D_*=\frac{|\operatorname{Van}(\alpha_*)|^2}{m^6 b^4 A_0^2}=c_D D_K,\qquad
 Z_*=c_Z Z,\qquad Y_*=Y,\\
 c_D=\frac{d^{12}}{t_\beta^4},\qquad
 c_Z=\frac{t_\eta^{1/3}t_\beta^{2/3}}{d}.
 \end{gathered}
\end{equation}
In fact the two unnormalized marks there are $d X_1$ and
$(d^2/t_\beta)Y_1$, both to be divided by $D_*^{1/6}$. Consequently
$dD_*\,dZ_*\,dY_*=c_Dc_Z^3\,dD_K\,dZ\,dY=H_0\,dD_K\,dZ\,dY$.
Thus the real measure of~\cite[\bsspage{24}{(5.8)} and \bsspage{75}{\S18.7}]{cm}, per ordered
sign pattern, becomes
\[
   \frac{2^{15}V_1 V_0}{4^{r+s-1}r!\,2^s}\,
               H_0(mb/q)^3\,dD_K\,dZ\,dY ,
\]
where $V_1,V_0$ are the covolumes in the real groups corresponding
to $v_{1,p},v_{0,p}$. We sum over the ordered patterns, since the
division by $r!\,2^s$ already accounts for the automorphisms of
the real algebra.

The count of frames is carried out one Pfaffian at a time.
It will therefore be useful to express the Pfaffian $c_l=P(l,l)/2$
of $l$ in terms of $D_K$ and the two marks. As in~\cite[\bsspage{58}{(14.11)}]{cm},
interpolation gives
\begin{equation}\label{q:pf}
 \begin{split}
    c_l&=\frac{D_K^{1/6}(t_\eta t_\beta)^{2/3}}{m q^2}\,a(Z,Y),\\
   a(Z,Y)&=-|\operatorname{Van}(Z^2)|\sum_i
          \frac{\mathbf e_iY_i^2}{\prod_{j\ne i}(Z_i^2-Z_j^2)},\qquad
            |a(Z,Y)|=|\det(1,Z^2,\mathbf e Y^2)|.
 \end{split}
\end{equation}
Indeed $\ell_i=m^2 b^2a_0/\prod_{j\ne i}(\alpha_i-\alpha_j)$ and
$|\operatorname{Van}(\alpha)|=m^3 b^2 a_0\sqrt{D_K}$. Thus at normalized Pfaffian $\pm1$ the
discriminant variable of~\cite[\bsspage{58}{(14.12)}]{cm} is now
\[
           \mathscr D=\left(\frac{m q^2}
          {(t_\eta t_\beta)^{2/3}|a(Z,Y)|}\right)^6 .
\]
The quantities $Z,Y$ remain fixed on changing the Pfaffian by radial scaling.
The exponents of the scaling of $B,\alpha,\Pi,D_K$ are unchanged, since the
factors $d,t_\eta,t_\beta$ are fixed.

\subsection{Product of the measures}

For each fixed triple $m,b,q$ the product formula gives
\begin{equation}\label{q:cancel}
   H_0(mb/q)^3
           \prod_p\big(|H_0|_p\,|mb/q|_p^3\big)=1 .
\end{equation}
Each mark is primitive with probability $1-p^{-3}$. Conditional on
the cubic algebra $K_p$ with $j$ factors, each ordered pair of allowed
squareclasses now has mass $2^{2-2j}$ before inserting the content factors, by
\eqref{q:measure}. This is $|C(K_p)|^{-2}$. In particular the local measure on
all allowed pairs need not be a probability. In the estimates below we divide
it by its total mass at each of the finitely many modified places, and restore
the product of the masses at the end. If any allowed set is empty the assertion
is immediate.

Write $\mu(\calA)$ for the finite product in~\eqref{q:pairmass}.
Multiplying the remaining factors as in~\cite[\bsspage{65}{(16.10)}]{cm}, including
the factor $1/2$ in~\eqref{q:orbwt}, we obtain, per real sign pattern,
\begin{equation}\label{q:formal}
      \frac{\mu(\calA)}{4^{r+s-1}r!\,2^s\zeta(3)^3}\,
                               dD_K\,dZ\,dY .
\end{equation}
The two marks account for two of the three factors of
$\zeta(3)^{-1}$. We shall recover the count of unmarked pairs
by removing both of these factors in Section~\ref{q:count}.

\section{Bounds on the auxiliary lattices}\label{q:bounds}

\subsection{The cubic lattices and the index of the first mark}

The count of frames in~\cite[\bsspage{64}{Proposition~16.3}]{cm}
is made in a bounded region of the real group variables. We must
therefore show that, with few exceptions, each marked pair has
a representative in this region. We begin with two estimates
for a single nontrivial class
$\gamma\in\sq(K)$ of square norm, unramified outside $\SPl$ at
the finite places. These extend~\cite[\bsspage{32}{Lemma~8.1} and
\bsspage{33}{Proposition~8.2}]{cm}. All implied constants in what
follows may depend on the fixed set $\SPl$.

For $X<D_K\le2X$ put
\[
 L_\gamma=D_K^{-1/6}t_\gamma^{-1/3}\sqrt\gamma\,J_\gamma,\qquad
 H(\gamma)=\max\{\lambda_3(L_\gamma),\lambda_3(L_\gamma^\vee)\},
 \qquad B(K)=\frac{D_K^{1/4}}{\lambda_1(O/\Z)} .
\]
Here the $\lambda_i$ are successive minima, the dual is Euclidean,
and $O/\Z$ has the quotient metric. We identify a purely imaginary
axis at a real embedding with $\R$ by an isometry. In particular,
$L_\eta$ and $L_\beta$ are the two lattices of covolume one in
\eqref{q:normalize}.

\begin{lemma}\label{q:oneclass}
Among the pairs $(K,\gamma)$ above, for $V\ge1$ we have
\begin{equation}\label{q:cubicbounds}
 \#\{H(\gamma)\ge V\}\ll_\eps X^{1+\eps}/V^3,\qquad
 \#\{B(K)\ge V\}\ll_\eps X^{1+\eps}/V^2 .
\end{equation}
Moreover, for every $\sigma>0$ there are $\nu,\delta>0$ such that,
apart from $O_\sigma(X^{1-\delta})$ cubic fields, for every such
class $\eta$ and every primitive $x\in J_\eta$ with
$\|\sqrt\eta\,x\|\le X^{1/6+\nu}$ we have
\begin{equation}\label{q:index}
                         m,b\le X^\sigma .
\end{equation}
\end{lemma}
\begin{proof}
Choose bases of $J_\gamma$ and $O/\Z$ and form the two symmetric
ternary matrices $H_1,H_2$ of the pairing
\[
              (v,w)\longmapsto\gamma vw\bmod\Z.
\]
They are integral since $\gamma J_\gamma^2=\mathfrak a_\gamma
\subset O$. They determine $(K,\gamma)$ as in~\cite[\bsspage{32}{\S8.1}]{cm}.
Indeed the two coefficient functionals are independent, so that
$H_1^{-1}H_2$ acts by a nonscalar element of $K$ and generates $K$.
After we identify this one-dimensional $K$-space with $K$, the common
kernel of $H_1(1,\cdot)$ and $H_2(1,\cdot)$ is a line $\Q z$.
If $1$ corresponds to $k$ in the original coordinates, then
$\gamma k^2z\in\Q^\times$. Since $\Nm(\gamma)$ is a square,
$z\Nm(z)$ represents the squareclass of $\gamma$.

For reduced bases, with the longer vector of $O/\Z$ first and
$s_i=\lambda_i(L_\gamma)$, the entries satisfy
\[
 |(H_1)_{ij}|\ll X^{1/12}s_i s_j/B(K),\qquad
 |(H_2)_{ij}|\ll X^{1/12}s_i s_j B(K).
\]
Indeed the only extra factor in the bounds of~\cite[\bsspage{32}{Lemma~8.1}]{cm}
is $t_\gamma^{2/3}$, which is bounded. The matrix $H_1$ is
nonsingular, and the two $(1,1)$ entries cannot both vanish since
$\gamma$ is nontrivial of square norm. The box count and the
multiplicity from the triangular changes of basis in the proof of
that lemma therefore apply without change, giving~\eqref{q:cubicbounds}.

To prove~\eqref{q:index}, take $\gamma=\eta$ and omit the fields
for which either $H(\eta)$ or $B(K)$ exceeds $X^\nu$, using
\eqref{q:cubicbounds}. We may now complete $x$ to a basis in
coordinates of size $X^{O(\nu)}$ relative to a reduced basis, by
B\'ezout's identity. With $x$ first, the entries of both matrices
are bounded by $M=X^{1/12+O(\nu)}$. Write
$((H_1)_{11},(H_2)_{11})=m(c_1,c_2)$, with $\gcd(c_1,c_2)=1$.
The primitive combination of coefficient functionals vanishing on
$\alpha$ is $\pm\ell$. Applying the determinant calculation
of~\eqref{q:det} to $\ell(\eta vw)$ on $J_\eta$, we obtain in
place of~\cite[\bsspage{34}{(8.3)}]{cm}
\[
              |\det(c_1H_2-c_2H_1)|=t_\eta^2 b^2 a_0 .
\]
In particular $b^2$ divides this nonzero determinant. The count of
integral matrix pairs in~\cite[\bsspage{34}{proof of Proposition~8.2}]{cm}
bounds the number with $m>Z$ or with a square divisor larger than
$Z^2$ by $O_\eps(M^{12+\eps}/Z)$. Taking $Z=X^\sigma$ and
then $\nu,\eps$ sufficiently small proves~\eqref{q:index}.
\end{proof}

For fixed $K$ there are $O(h_2(K))$ choices for either class by
the valuation argument in Section~\ref{q:lift}, and
$h_2(K)\ll_\eps X^\eps$ by~\cite[\bsspage{6}{(1.2)}]{cm}. Thus a set of
$O(X^{1-\delta})$ cubic fields accounts for $O(X^{1-\delta/2})$
pairs, on taking $\eps<\delta/4$. In particular, given $\tau>0$,
we may suppose that $H(\gamma)\le X^\tau$ for each of
$\eta,\beta,\eta\beta$, at the cost of omitting $O_\tau(X^{1-c})$
pairs for some $c>0$.

\subsection{The quartic lattice}

We must also bound the shape of the lattice $U$ in the metric
used for counting. We do this by exhibiting $U$, up to a change
of metric, as the exterior square of a lattice in a quartic field.
The point of the following calculation is to remove the possibly
large factor $a_0$ from the norm of the ideal to which we apply
the gap estimate of~\cite[\bsspage{26}{Theorem~6.1}]{cm}.

We choose an integral $S$ on the rational translation line
for which $T$ is integral, as in Section~\ref{q:glue}. Replacing $S$ by $S+rD$ adds $rA_0 I_4$
to $T$, so leaves $T_0$ and $f'(T)$ unchanged, where $f$ denotes
the characteristic polynomial of the chosen $T$.
Let $t_1,\ldots,t_4$ be the roots of $f$. By~\eqref{q:T}
and~\eqref{q:B}, the six sums $t_i+t_j-t_0$ with $i<j$ are the
six conjugates of $d\sqrt\alpha$. Thus the algebra on the six pairs of roots is $E=K(\sqrt\alpha)$
with the complementary pairs giving $K$. The action on the four
roots is the affine action of $\eta$ of Section~\ref{q:lift}.
Indeed the map $H^1(\Q,V)\to\sq(K)$ taking an affine action to
its double cover of the three partitions is injective, and this
cover has class $\alpha$ in $\sq(K)$.
In particular $\Q[T]$ is the quartic field $L$ associated to $\eta$.
Factoring differences as in~\cite[\bsspage{15}{(3.5)}]{cm} and using~\eqref{q:t},
we obtain the following analogue of~\cite[\bsspage{30}{(7.3)}]{cm}.
\begin{equation}\label{q:I}
  |\disc f|=|\operatorname{Van}(\alpha_*)|^2,\qquad
   [\OO_L:\Z[T]]=\frac{d^6m^3b^2a_0}{t},\qquad D_L=t^2D_K .
\end{equation}
Here $t$ is bounded in terms of $\SPl$ by \eqref{q:t} and the finite list
of local algebras.

Two lattices will be called commensurable with bounded index if the two indices
of their intersection are bounded in terms of $\SPl$. Identify the six-space
with $E$ by $(v,w)\mapsto v+\sqrt\alpha\,w$. At the primes outside $\SPl$ the
lattice $U$ is an ideal of $\OO_E$ locally, by the same calculation as in
\cite[\bsspage{30}{Lemma~7.1}]{cm}. At the remaining primes it is commensurable with bounded
index with
\[
                  \gb^{-1}J_\beta(O+\sqrt\alpha J_\alpha).
\]
In fact $J_\alpha J_\beta$ and $J_{\alpha\beta}$ differ only by prime factors
common to $\mathfrak a_\alpha$ and $\mathfrak a_\beta$, with exponents at most
one. Now use \eqref{q:bounded}. The order $O+\sqrt\alpha J_\alpha$ has relative
discriminant $4\mathfrak a_\alpha$ over $O$, hence bounded index in $\OO_E$.
Consequently there is an integer $D_0$ supported on $\SPl$ and fixed
independently of the fields and marks such that $D_0\OO_E U\subset U$.

Identify $\Q^4$ with $L$ as module for $T$, put $I_0=\Z^4$ in this coordinate,
and $I=\OO_L I_0$. For $z\in\OO_L$, the Lie action of multiplication by $z$ on
the exterior square is multiplication by the edge element with entries
$z_i+z_j$. The latter is in $\OO_E$. Thus $D_0 z$ has integral Lie action on
$U$. Reading the off-diagonals and the sums of pairs of diagonal entries on
coordinate two-vectors shows that the matrix of $D_0 z$ is integral up to a
scalar. Since its eigenvalues are integral, that scalar is integral as well.
Therefore
\[
                       D_0 I\subset I_0\subset I .
\]
In particular $\iota=[I:I_0]$ is bounded and supported on $\SPl$.

Write $A'=A/2$. Since $T$ is self-adjoint for $A'$ we may set
\begin{equation}\label{q:kap}
 A'(v,w)=\Tr_{L/\Q}(\epsilon vw),\qquad
            \kappa=f'(T)/\epsilon,\qquad
                 J=I^{-1}\gD_L^{-1},
\end{equation}
where $\gD_L$ denotes the different. We claim that for a fixed integer $D_1$ supported on $\SPl$,
\begin{equation}\label{q:ideal}
      D_1^2\kappa J^2\subset\OO_L,\qquad
       |\Nm(D_1^2\kappa J^2)|\ll_{\SPl}m^6b^4,\qquad
              \kappa\notin\Q^\times L^{\times2}.
\end{equation}
Indeed put $\gC=\epsilon I^2\gD_L$ and $\gR=f'(T)\gD_L^{-1}$. We have
\[
     |\Nm\gC|=A_0^2/\iota^2,\qquad
     \Nm\gR=[\OO_L:\Z[T]]^2,\qquad \kappa J^2=\gR\gC^{-1}.
\]
The first identity follows by taking the Gram determinant of $A'$
on $I_0$. For the second, $\gR$ is the conductor of $\Z[T]$ in
$\OO_L$ by trace duality, and its norm is the ratio of the two
discriminants. The last identity follows at once from~\eqref{q:kap}.

We recall the argument of~\cite[\bsspage{30}{proof of Proposition~7.2}]{cm} for
the inclusion $\gR\subset\gC$ away from $\SPl$, since it explains
the cancellation of $a_0$. There $I=I_0$, so $\gC$ is integral,
and it suffices to consider $p\mid a_0$. On the trace dual
$I^\vee=I^{-1}\gD_L^{-1}$ the image $A'I$ is $\epsilon I=\gC I^\vee$.
Since $A'(D/2)=A_0 I_4$ and $T^t=A'S/2$, this image contains
$pI^\vee$ and $T^t I^\vee$ locally. Hence $p,T\in\gC_p$.
The quotient $\OO_{L,p}/\gC_p$ is therefore an $\F_p$-algebra of
dimension two, by the norm formula. The image of the conductor is
an ideal contained in the scalars, since $\gR_p\subset\Zp[T]$.
It must be zero, as every nonzero scalar is a unit.

At the remaining primes $D_0^2\gC$ is integral because
$D_0 I\subset I_0$. Its norm has bounded valuation at these
primes. Thus a fixed $D_1$, supported on $\SPl$, suffices to make
$D_1^2\gR\gC^{-1}$ integral everywhere. By~\eqref{q:I} its norm is
\[
         \frac{D_1^8d^{12}\iota^2}{t^2t_\beta^4}\,m^6b^4 .
\]

It remains to show that $\kappa$ is not a rational multiple of a
square. Take the coordinate $\lambda_{ij}$ of the vector $1\in E$
on the exterior square in embedding coordinates of $L$. For the partition $r$
through $ij$, the analogues of~\cite[\bsspage{31}{(7.5)--(7.6)}]{cm} are
\begin{equation}\label{q:edge}
    \epsilon_i\epsilon_j\lambda_{ij}^2=-A_0\ell_r\beta_r,\qquad
  \kappa_i\kappa_j=
       \left(\frac{f'(t_i)f'(t_j)\lambda_{ij}}
            {d^2a_0t_\beta b m(t_i-t_j)}\right)^2\beta_r^{-1}.
\end{equation}
Indeed, a vector $(v,w)$ has $ij$ coordinate
$\lambda_{ij}(v_r+(t_i+t_j-t_0)w_r/d)$, since $B/d$ acts
as multiplication by $\sqrt\alpha$. For the first identity use
$(\Wdg^2 A')|_{\Lambda_1\times U}=A_0\langle\, ,\,\rangle|_{\Lambda_1\times U}$
of~\cite[\bsspage{29}{(7.2)}]{cm}, valid with $A_0=\Pi/8$. The
coefficient of $w_r$ inside the parentheses changes sign on the
complementary edge. Orthogonality to the second summand thus
forces the two edges to contribute equally on the first. For
the second identity use
\[
              f'(t_i)f'(t_j)=-(t_i-t_j)^2 d^4
                          \prod_{s\ne r}(\alpha_r-\alpha_s).
\]
The expression in parentheses in \eqref{q:edge} is defined on the unordered
edges since both $\lambda_{ij}$ and $t_i-t_j$ are alternating. The edge product
represents the class of $\beta$ in $E^\times/E^{\times2}$, nontrivial by
independence. A rational class would have trivial edge product. This proves
\eqref{q:ideal}.

\subsection{Comparison of the two orthogonal lattices}

To apply the count of frames, we must show that almost every
marked pair has a representative of the size required
in~\cite[\bsspage{61}{Proposition~15.3}]{cm}. We first consider the lattice of
rank six. As in~\cite[\bsspage{31}{(7.7)}]{cm}, we give it the Euclidean metric
\[
     \|(v,w)\|^2=2\sum_{i=1}^3|\ell_i\beta_i|
                              (|v_i|^2+|\alpha_i||w_i|^2).
\]
The factor $d$ in $B$ cancels in this metric since the identification with $E$
uses $B/d$. By~\eqref{q:edge} and the calculation
in~\cite[\bsspage{31}{Proposition~7.3}]{cm}, $U$ in this metric is the exterior square of the
unimodular Euclidean lattice $A_0^{-1/4}\sqrt\epsilon\,I_0$. In view of the
bounded index of $I_0$ in $I$, its dual is commensurable with bounded index, up
to conjugations and signs, with $A_0^{1/4}(\sqrt\epsilon)^{-1}J$.
Multiplication of the latter coordinate lengths by $D_1
A_0^{-1/4}|f'(t_i)|^{1/2}$ gives the twisted ideal in \eqref{q:ideal}.

For $X<D_K\le2X$ write $\widehat Z=Z/\|Z\|$ and similarly
for $Y$. Following~\cite[\bsspage{36}{(9.8)} and \bsspage{75}{\S18.7}]{cm},
we call a marking \emph{admissible} for $h>0$ if
\[
        X^{-h}\le\|Z\|,\|Y\|\le X^h,\qquad mb\le X^h,
\]
and each of
\[
  |\widehat Z_i|,\quad |\widehat Y_i|,\quad
  |\widehat Z_i^2-\widehat Z_j^2|,\quad
  |\widehat Y_i^2-\widehat Y_j^2|,\quad
  |\det(1,\widehat Z^2,\mathbf e\widehat Y^2)|
\]
is at least $X^{-h}$, for all $i\ne j$. Only the determinant
involves the signs $\mathbf e$. For such a marking, the
$|\alpha_i|,|\alpha_i-\alpha_j|$ lie
between $X^{1/3-O(h)}$ and $X^{1/3+O(h)}$, and all $|f'(t_i)|=X^{1/2+O(h)}$ by
factoring the differences. Fixed multipliers are harmless in these comparisons.
For any prescribed sufficiently small $\tau>0$, take $h$ small enough in
terms of $\tau$ that $m^6b^4\le X^{6h}$ makes the norm in
\eqref{q:ideal} at most $(t^2X)^{\tau/5000}$. Since the stabilizer of a letter is maximal
in $S_4$, $L$ is primitive. By~\eqref{q:ideal} we may therefore
apply~\cite[\bsspage{26}{Theorem~6.1}]{cm} to $D_1\sqrt\kappa\,J$. The proof of
that theorem uses the bound for integral points deduced from
Vojta's inequality in~\cite[\bsspage{76}{Theorem~A.1}]{cm}. Outside
$O_\tau(X^{1-c})$ quartic fields, for some $c>0$, each ratio of
successive minima is less than $(t^2X)^\tau$. Each exceptional
quartic field determines just one cubic resolvent. On the remaining
fields the four-dimensional lattice, being unimodular with all
ratios of minima bounded by $X^{O(\tau)}$ after the above changes
of scale, has a basis and inverse basis of size $X^{O(\tau)}$.
We may change one sign to preserve orientation. Taking exterior
squares gives the required basis of $U$.

The two primitive summands, divided by $H=X^{1/12}$, have the
same bounds by~\eqref{q:cubicbounds}. Indeed, as
in~\cite[\bsspage{36}{\S9.3}]{cm}, we obtain them from the normalized
lattices for $\beta$ and $\eta\beta$ by enlargements of index
$b\le X^h$ and changes of coordinate lengths by factors $X^{O(h)}$.
For the second summand we also use~\eqref{q:bounded}, since its
actual lattice is commensurable with bounded index with $\Lambda_2$.

We turn next to the lattice $\Gamma_\zeta$ of Section~\ref{q:frames}.
To normalize the Pfaffian to $\pm1$ we replace $l$ by $l/\rho_l$,
where $\rho_l=\sqrt{|c_l|}$, and multiply the $W_l$ and $W_l^*$
coordinates of $F$ by $\rho_l$ and $\rho_l^{-1}$, respectively.
We must bound the middle quotient $\mathcal E^\perp/\mathcal E$,
where the orthogonal complement is taken for the split pairing,
as in~\cite[\bsspage{35}{(9.4)--(9.5)}]{cm}.
In the notation of~\cite[\bsspage{35}{Proposition~9.1}]{cm}, put
\[
  C^2=|c_l|\cov(\Lambda_1/\Z l),\quad r_0=t_0/(2A_0),\qquad
       \Torr=\begin{pmatrix}C&r_0 C\\0&C^{-1}\end{pmatrix}\Z^2 ,
\]
where $\Torr$ has area one. Since $S=T_0D/A_0+r_0D$, the shear
of~\cite[\bsspage{58}{\S15.1}]{cm} subtracts
$\rho_l^2\phi_l^{-1}(T_0D/A_0)$ from the rescaled graph map. The middle quotient, with its
Euclidean quotient metric after this shear, is the tensor product
of $\Torr$ and the area-one normalization of $\Lambda_1/\Z l$.
For the latter, it suffices to complete $l/H$ to a basis of
$\Lambda_1/H$ and project. To bound $\Torr$
we use the first mark.

Put $z=\sqrt\eta\,x$, $z_*=dz$, $n_*=e_3(T_0)$ and
$z_*^\#=n_*/z_*$, where $e_3$ is the third elementary symmetric
function. We claim that for every integral lift $S$ the projections of
\begin{equation}\label{q:two}
     D_2z_*^\#,\qquad D_2(z_*^3+t_0 z_*^\#)/A_0
\end{equation}
along $z$ belong to the projection of $\sqrt\eta J_\eta=zJ_\alpha$,
where we may take $D_2=4d t_\beta^2\prod_{p\in\SPl}p$.

Indeed $n_*^2=\Nm\alpha_*=d^6\Nm\alpha$, so that
$2v_\gp(n_*)\ge v_\gp(\alpha)$ at every prime $\gp$ of $K$.
Thus $n_*/\alpha\in J_\alpha$, and both
$d z_*^\#=z(n_*/\alpha)$ and $z_*^3$ belong to $zJ_\alpha$.
Since $A$ has even entries, $4t_0$ is integral for every integral
$S$. As $a_0$ is squarefree, this proves the claim except possibly
at $p\mid a_0$ outside $\SPl$.

At such a prime $T=SA/4$ has rank at most two modulo $p$, and
the complementary lattice is $J_{\alpha_*,p}\Lambda_1$ locally.
Hence~\cite[\bsspage{15}{Proposition~3.3, (3.7)--(3.8)}]{cm} gives
\[
  \alpha_*-\tfrac12\Tr(T^2)+t_0n_*/\alpha_*
                              \ \in\ A_0J_{\alpha_*,p}.
\]
Multiplying by $z_*/A_0$ gives the desired inclusion modulo the
line of $z$, since $z_*J_{\alpha_*}=zJ_\alpha$. This proves the
claim, as membership in the quotient lattice can be checked at
each prime. The projections are independent, since division of
$z,z_*^\#,z_*^3$ by $z$ gives nonzero scalar multiples of
$1,\alpha^{-1},\alpha$, and $\alpha$ has degree three.

As in~\cite[\bsspage{36}{(9.7)}]{cm}, map $(C,0)$ and $(0,2/C)$
to the projections of $D_2z_*^\#$ and $D_2z_*^3/A_0$, respectively,
multiplying both images by $D_K^{-1/6}t_\eta^{-1/3}\|Z\|^{1/2}$
to normalize the projected lattice. The first column and twice the
second column of $\Torr$ then map to the two normalized projections
in~\eqref{q:two}. The map is therefore nonsingular.
To bound its norm, we use the Vandermonde identity and~\eqref{q:pf}
to obtain
\[
 A_0=H^6 X^{O(h)},\qquad |\ell_i|=H^{-2} X^{O(h)},\qquad
 \|l\|,\,|c_l|^{1/2}=H X^{O(h)},\qquad C=H^2 X^{O(h)} .
\]
Here the last equality follows from
$\cov(\Lambda_1/\Z l)=\sqrt{8A_0}/\|l\|$ in the positive metric,
and the estimates hold in both directions. The two images have
lengths at most $H^2 X^{O(h)}$ and $H^{-2}X^{O(h)}$, respectively,
so the norm of the map is $X^{O(h)}$ at most. Twice any nonzero
vector of $\Torr$ thus maps to a nonzero vector of the normalized
projection. The latter has first minimum $\gg X^{-O(\tau)}$,
by completing $Z$ to a basis of $L_\eta$ as in
Lemma~\ref{q:oneclass}. The same lower bound follows for $\Torr$.
Since $\Torr$ has area one, it has a basis and inverse basis
of size $X^{O(\tau)}$.

This verifies the hypotheses used in the proof
of~\cite[\bsspage{61}{Proposition~15.3}]{cm}. Indeed, we have bounded the bases
for $U$, for the two primitive summands after scaling, and for
both binary factors of the middle quotient. The last two
bases give an integral hyperbolic basis of the quotient, since
the pairing is, up to sign, the product of the two alternating
area forms. The same shear as in that proof applies, and the
change of scale~\eqref{q:stars} costs only fixed factors. Consequently,
given any sufficiently small $\theta>0$, we may first choose
$\tau$ sufficiently small in terms of $\theta$ and then $h_0$
sufficiently small in terms of $\tau$. Outside $O(X^{1-c})$
pairs, every admissible marking with $0<h\le h_0$ then has,
for each lift, a representative on which the function
in~\cite[\bsspage{59}{(15.3)}]{cm} is at most $X^\theta$.

\section{The count of the independent pairs}\label{q:count}

We now prove Theorem~\ref{q:pair}. We fix the real patterns up to
permutation, with $\eta$ trivial at infinity. At each $p\in\SPl$ we
fix a cubic algebra and an orbit of pairs of classes. Thus $d$,
$t_\eta$ and $t_\beta$ are fixed. The integers $m,b,q$, however,
depend on the marks. We must therefore determine how many
congruences are needed to recognize given values of these integers
and to compute the weights of Proposition~\ref{q:weight}.

\subsection{The local tests}

Write $\mu_p$ for the sum at $p$ in \eqref{q:pairmass}, putting $\mu_p=1$
outside $\SPl$. Choose the cubic algebra and the two local classes with masses
as in that sum, divided by $\mu_p$. In these data choose independently two
primitive vectors in $J_{\eta,p},J_{\beta,p}$ according to their normalized
measures. Let $P_p(i,j,k)$ be the resulting probability that the three
valuations of $m,b,q$ are $i,j,k$, respectively. Let $B_{p,i,j,k}$ be the
characteristic function of the local tests of Proposition~\ref{q:weight}, with
these valuations, multiplied by $\omega_p$. By \eqref{q:measure} its integral
in the integral matrix coordinates is
\begin{equation}\label{q:finprob}
 a_p^*\,|H_0|_p\,\mu_p\, p^{-3(i+j-k)}P_p(i,j,k),
 \qquad
 a_p^*=|2^{16}|_p\,2^{\ind_{p=2}}v_{1,p}v_{0,p}(1-p^{-3})^3.
\end{equation}
Here we have used $(1-p^{-1})(1+p^{-1}+p^{-2})=1-p^{-3}$
and the two primitivity factors. We set the tests equal to zero
on the singular locus. Since $q\mid b$, we need only $0\le k\le j$.

We choose the triples of exponents independently at the various
primes according to these distributions. For
$p\notin\SPl$ we have $P_p(0,0,0)=1-O(p^{-2})$
by~\cite[\bsspage{24}{(5.9)}]{cm}. At each of the finitely many remaining
primes the indices are finite almost surely, since the discriminant
of $\eta x^2$ vanishes on a set of measure zero. Thus almost surely
only finitely many triples are nonzero and all three products
$m,b,q$ are finite. In particular,
\begin{equation}\label{q:moment}
                       \Pr(mb>T)\longrightarrow0
                       \qquad(T\longrightarrow\infty).
\end{equation}
We need no uniform estimate in the primes of $\SPl$ for this limit.

\begin{lemma}\label{q:precision}
Let $P_*=C_*\Pi\disc(\alpha_*)\det(\alpha_*)$, with a fixed integer $C_*>0$
clearing the polynomial denominators. For each $e\ge1$ the function
\[
              B_{p,i,j,k}\ind_{\ordp P_*<e}
\]
has level dividing $p^{C_1(e+1)}$ for a fixed $C_1$. In the integral matrix coordinates the measure of
$\ordp P_*\ge e$ is $O(p^{-c_1 e+C_1})$ for a fixed $c_1>0$.
\end{lemma}
\begin{proof}
The polynomial is that of~\cite[\bsspage{62}{(16.4)} and \bsspage{63}{Lemma~16.2}]{cm}, since the operator
computed on the matrix coordinates is $B$, whose square on the first summand is
$\alpha_*$. This proves the measure assertion and the assertion on the level
away from $\SPl$. In the latter we use that $B/d$ and $B$ differ by a unit and
$t_\beta^2$ is a unit square there.

Now fix $p\in\SPl$ and compare an accepted point with
$\ordp P_*<e$ to a second point congruent to it modulo $p^n$.
Take $n$ a sufficiently large multiple of $e+1$, and call two
quantities close if their difference has valuation at least
$n-O_{\SPl}(e+1)$. We use tildes for the second point.

In the basis $\mathbf u$ of the first summand, multiplication
by $\alpha$ is self-adjoint for $P$. The matrices of $\alpha$
and $\widetilde\alpha$ are close, by computing $(B/d)^2$ with
a unit minor of $\mathbf u$. Their denominators are bounded, and
the valuations of $\Pi,\disc(\alpha),\det\alpha$ are $O_{\SPl}(e+1)$
by the definition of $P_*$. Hence~\cite[\bsspage{62}{Lemma~16.1}]{cm}
gives a matrix $U_0$ close to the identity that identifies the two cubic algebras and their modules, with the
two generators close. The bound on $\ordp\det\alpha$ shows that
$\widetilde\alpha/\alpha$ is a square close to one. Since
$[O_p:\Zp[\alpha]]$ has valuation $3i+2j+\ordp a_0=O_{\SPl}(e+1)$,
both this valuation and the content valuation $i$ are unchanged.
Thus $j$ is unchanged as well.

Write $g$ for the characteristic polynomial of $\alpha$. With
$m=p^i$, $b=p^j$, interpolation gives
\[
 \ell(v)=\Tr(\mu v),\qquad
 \mu=\frac{m^2b^2a_0}{g'(\alpha)},\qquad
 P(v,w)=\Tr(-2\mu\beta vw).
\]
By the same lemma, the ratios of the two derivative values and
of the two trace coefficients $-2\mu\beta$ are squares close to
one, also at $2$. Since $a_0=\Pi/(8t_\beta^2)$, the same holds
for $\mu$ and $\beta$. Hence the classes and the ideals
in~\eqref{q:Js} agree, as do $\gq$ and $\gb$, since $\gq^{-1}$
is the trace dual of $O_p$ divided by $\mu$.

Finally, the six columns $C=(\mathbf u,(B/d)\mathbf u)$ have
Gram determinant $-\Pi^2\det\alpha$ by skew symmetry. Thus
$C^{-1}$ has entries of size at most $p^{O_{\SPl}(e+1)}$, and
$\widetilde C(U_0\oplus U_0)C^{-1}$ is close to the identity.
It therefore identifies the full integral lattices. The two
first columns differ in the common coordinate by an element of
$p^{j+1}\Lambda_1\subset pJ_{\beta,p}$, so their orders modulo
$J_{\beta,p}$ agree. This argument does not require the integral
orthogonal complement to be an ideal.

It remains to check the weight. The reference lattices in~\eqref{q:bounded}
agree in the common coordinates. So do their Gram matrices to the
stated precision. Indeed each trace coefficient has been multiplied
by a unit close to one, and multiplication by an element of $O_p$
preserves both reference ideals. Membership of any intermediate lattice in
$\calL_p$ can be tested using its basis relative to these reference lattices.
Both the basis and inverse have denominators bounded by $p^N$. Integrality,
evenness and unimodularity of its pairing are therefore unchanged, and the
intersection with the first summand is unchanged as well. Thus $|\calL_p|$
agrees at the two points. Finally $k_p$ is unchanged since its valuation is
bounded. This proves the assertion.
\end{proof}

\subsection{Counting the marked pairs}

We shall count the two marks at the same scale. For the upper
bound we may omit local tests at large primes. For the lower bound
we must show that omitting these tests introduces few extraneous
frames. We shall keep the contents bounded in the latter argument
and then remove the bound by~\eqref{q:moment}.

Write $N(X)$ for the number of pairs in Theorem~\ref{q:pair} with
$X<D_K\le2X$, still with the first character trivial at infinity.
In view of the Davenport--Heilbronn theorem and~\eqref{q:formal},
our aim is to prove
\begin{equation}\label{q:go}
 N(X)/X\longrightarrow \zeta(3)^2 c_{\calA},\qquad
 c_{\calA}=\frac{|\calA_\infty|\prod_p\mu_p}
                      {4^{r+s-1}r!\,2^s\zeta(3)^3}.
\end{equation}
Choose a nonnegative smooth test $\Psi(Z,Y)$ of integral one as
in~\cite[\bsspage{67}{Proposition~17.1}]{cm}, a finite sum of products, invariant under the
choices of square roots and orderings of the embeddings.
Take both lengths comparable to one on its support. Require that
no coordinate vanish, that the three squares in either vector be
distinct, and that $\det(1,Z^2,\mathbf eY^2)$ be nonzero for every
allowed sign pattern. These conditions exclude only finitely many
proper algebraic sets. Put
\[
             R=X^\rho,\qquad
             \Psi_R(Z,Y)=R^{-6}\Psi(Z/R,Y/R).
\]
Here and below $\rho$ is a sufficiently small positive constant.

For fixed $m,b,q$ we count the full frames of
Section~\ref{q:frames} by~\cite[\bsspage{64}{Proposition~16.3}]{cm}.
The smooth partition $W_{R_0}$ of~\cite[\bsspage{60}{(15.4)}]{cm},
with $R_0=X^\theta$, divides the weight of an orbit among its
representatives. It is evaluated on the frame normalized to
Pfaffian $\pm1$. Its sum $w_{R_0}$ over the orbit is at most one,
and equals one if some representative has the function
in~\cite[\bsspage{59}{(15.3)}]{cm} at most $R_0$.
For a smooth nonnegative function $f$ supported in
a fixed compact subinterval of $(0,\infty)$, count the frames
with the weights
\[
       \frac1{2X}\,W_{R_0}\,f(D_K/X)\,\Psi_R(Z,Y)
                          \prod_{p\in I} b_p'.
\]
Here $I$ is a finite set of primes. The $b_p'$ are tests as in
\cite[\bsspage{53}{\S14.2}]{cm}, with values in $[0,1]$ and respective levels
$p^{a_p}$, and $Q_0=\prod_{p\in I}p^{a_p}$. In particular, each test
is constant where the three projected columns are dependent modulo
$p$. On the complement it is a function of the integral matrices
of Section~\ref{q:glue} modulo $p^{a_p}$, invariant under
$\Wdg^2\SL_4(\Zp)$, determinant-one changes of basis fixing the
first column, and translations by $\Zp D$. The real quantities in the weights are computed from the frame
with the prescribed contents before imposing the finite tests.
We count on the regular real locus with the specified signature
and signs. In particular $\Xi$ has rank three over $\R$, $\Pi>0$,
$\alpha$ has distinct nonzero eigenvalues, and $l$ is cyclic
for $\alpha$ on the first summand. These conditions allow us to
recover the real data even if $\Xi$ fails to be primitive at an
omitted prime. The group of equivalences acts freely here. Indeed,
the first component of a stabilizing element fixes $l$ and commutes
with $B$, hence fixes the basis $l,Bl,\ldots,B^5l$ by cyclicity.
The second must then fix every column of $F$. The factor $1/2$
is that of~\eqref{q:orbwt}.

It is important to distinguish the measure on the marks from that
on the frames. Let $\lambda_p$ be the probability measure on
frames obtained by averaging over the Pfaffian in~\cite[\bsspage{56}{(14.6)}]{cm}. For a test supported on full rank it is
$\lambda_p(b_p')=k_p^\circ I_p(b_p')/(1-p^{-6})$, where $I_p$ is
integration in the integral matrix coordinates with primitive triple,
and $k_p^\circ$ is the volume ratio called $k_p$ in~\cite[\bsspage{51}{(13.5)}]{cm}.
This identity applies also to $B_{p,i,j,k}$ by monotone convergence,
using the truncations of Lemma~\ref{q:precision}. Put
\[
              u_p=\frac{k_p^\circ a_p^*}{1-p^{-6}},
          \qquad u_p=1+O(p^{-2}).
\]
For a triple $(m,b,q)$ with $mb\le X^\lambda$, the resulting sum is
\begin{equation}\label{q:master}
 c_{\calA}\left(\int f\right) J_\infty
   H_0(mb/q)^3\prod_p\frac{\lambda_p(b_p')}{u_p\mu_p}
       +O\left(X^{-\sigma_0+O(\theta+\lambda+\rho)}Q_0^A\right)
\end{equation}
for some fixed $\sigma_0,A>0$, with $b_p'=1$ off $I$. Here $J_\infty$
is obtained by averaging $w_{R_0}$ first on each real orbit,
using invariant probability measure on the group of equivalences
modulo its integral points, and then over the normalized orbits
with mark density $\Psi_R$, as in~\cite[\bsspage{64}{(16.6)}]{cm}.
In particular $0\le J_\infty\le1$.

To obtain~\eqref{q:master} from~\cite[\bsspage{64}{(16.8)}]{cm}, we use the tests
\[
        v\longmapsto f(v/c_D),\qquad
        (Z_*,Y_*)\longmapsto\Psi_R(Z_*/c_Z,Y_*) .
\]
By \eqref{q:stars} the summands agree on every regular frame,
even before the finite tests are imposed. In particular, the
partition is evaluated on this same frame, with $\Pi/8=A_0$. The two integrals in the main term
acquire the factors $c_D$ and $c_Z^3$, so their product acquires
exactly $H_0$. For a nonconstant sign pattern one sums over the
ordered patterns as in~\cite[\bsspage{75}{\S18.7}]{cm}. The finite factor
$k_*$ of~\cite[\bsspage{64}{(16.5)}]{cm} is $\prod_p u_p^{-1}$. In
\eqref{q:master} the product of the $\mu_p$ cancels that in
$c_{\calA}$.

The change of scale is fixed and positive. In particular it
preserves the normalized angular conditions on the two marks.
As in the deduction of~\cite[\bsspage{72}{(18.9)}]{cm}, the derivatives of the
real test, including the partition, up to the fixed order required
in~\cite[\bsspage{64}{Proposition~16.3}]{cm} are bounded by a fixed power of
$2R_0mbR$. This gives the asserted error. The tests of Lemma~\ref{q:precision}
have the required invariances, since the allowed lattices
in~\eqref{q:bounded} are transported with the two summands and
the content of $D$ is preserved.

For bounded $mb$, we shall also use
\begin{equation}\label{q:trunc}
                              J_\infty=1+o(1).
\end{equation}
Indeed the admissibility bounds of Section~\ref{q:bounds} hold for
$Z_*,Y_*$ with $C_0R$ in place of $X^h$, for a fixed $C_0$, by
\eqref{q:stars} and our choice of support. In~\cite[\bsspage{71}{Lemma~18.5}]{cm} take $U=X^{\theta/(3A_4)}$,
where $A_4$ is the exponent there. Taking $\rho<\theta/(3A_4)$
gives $R_0\ge(C_0RU)^{A_4}$ for large $X$, as required.

If $I$ contains $\SPl$ and the prime factors of $mb$, and we
use the actual local tests $B_{p,i,j,k}$ at $p\in I$, the finite
factor in \eqref{q:master}, including $H_0(mb/q)^3$, becomes
\begin{equation}\label{q:prob}
                  \prod_{p\in I}P_p(i,j,k)\prod_{p\notin I}u_p^{-1}.
\end{equation}
This follows from \eqref{q:finprob} and \eqref{q:cancel}.
We use this identity for the main terms, after approximating
the tests by congruence conditions as follows.

\subsection{The upper bound}

Let $f$ majorize the characteristic function of
$(1,2]$. Sum over $mb\le X^\lambda$ and $q\mid b$. Take $I$
to consist of the primes through $Y_0\ge\max\SPl$ and all prime
divisors of $mb$. At $p\in I$ use the majorant
\[
 B_{p,i,j,k}\ind_{\ordp P_*<e}+\ind_{\ordp P_*\ge e},\qquad
 e=C_2(1+i+j+e_*\ind_{p\le Y_0}),
\]
on the full-rank locus, and zero on rank failure. Here $e_*$ is
a positive integer. By Lemma~\ref{q:precision}, for large enough
fixed $C_2$ the effect on \eqref{q:prob} is to replace $P_p(i,j,k)$
by at most
\[
          P_p(i,j,k)+O_{\SPl}(p^{-6(1+i+j)-e_*\ind_{p\le Y_0}}).
\]
Indeed the normalizing factor we divide by is
$u_p|H_0|_p\mu_p p^{-3(i+j-k)}$. The combined level is
$\ll_{Y_0,e_*,\SPl}(mb)^{C_3}$ for a fixed $C_3$.
After summing over the contents the main term is at most
$c_{\calA}\int f$ times a factor tending to one as first $e_*$
and then $Y_0$ tend to infinity. To see this, sum the local errors
over $0\le k\le j$ and $i,j\ge0$. For $p>Y_0$ the term with
$i=j=k=0$ is $u_p^{-1}=P_p(0,0,0)+O(p^{-2})$ by~\cite[\bsspage{24}{(5.9)}]{cm}
and the estimate for $u_p$ above.
The sum of the local upper bounds is therefore
$1+O(p^{-2})$ at $p>Y_0$, and tends to one as $e_*$ tends to
infinity at each $p\le Y_0$. Taking $\theta,\lambda,\rho$
sufficiently small makes the errors in \eqref{q:master} summable
with sum $o(1)$ over the $O(X^{3\lambda})$ triples for fixed
$Y_0,e_*$.

Outside $o(X)$ pairs, every marking on the support of $\Psi_R$
has $mb\le X^\lambda$ by \eqref{q:index} with $\sigma=\lambda/2$,
provided $\rho<\nu$ for this choice of $\sigma$, since
$\|\sqrt\eta\,x\|\ll X^{1/6}R$.
For $\lambda\le h_0(\theta)$ and $\rho<\lambda/2$ every remaining
marking is admissible with $h=\lambda$. Section~\ref{q:bounds}
therefore gives $w_{R_0}=1$ on each of its lifts. The omitted
local weights are at most one.
Thus the upper sum includes at least the full weight of the
markings of each of these pairs, divided by $X$.

\subsection{The lower bound}

Let $0\le f\le\ind_{(1,2]}$ be smooth,
and keep $mb\le T_*$ for fixed $T_*$. In \eqref{q:master} take
$I$ to consist of the primes through $Y_0\ge\max(T_*,\max\SPl)$.
At these primes we use the actual tests multiplied by
$\ind_{\ordp P_*<e}$ for fixed~$e$. We must ensure that the cubic
algebra is a non-Galois field and that the two classes are
independent. Following~\cite[\bsspage{66}{Lemma~16.5}]{cm}, we require
that each of three possibilities occur at least once among the primes
$\max(T_*,\max\SPl)<p\le Y_0$. An unramified cubic field at one
prime ensures irreducibility, and a product of $\Qp$ and its
unramified quadratic extension at another rules out a cyclic field.
At a third prime we require the split algebra with the two local
classes independent. For fixed $Y_0$ these requirements give a
finite disjoint union of products of congruence conditions.
By the cubic masses and~\cite[\bsspage{24}{(5.9)}]{cm}, each possibility
has probability bounded below at every sufficiently large prime
even with zero exponents. By independence the loss tends to zero
as first $e$ and then $Y_0$ tend to infinity.

At every $p>Y_0$ we may replace the full list of local
conditions by two sufficient tests. As in~\cite[\bsspage{17}{(3.11)}]{cm},
put $A_1=\Pi/2$ and let $\Delta$ be the discriminant of
\[
      \tfrac12\det(sP+vR'),\qquad
      R'_{ij}=\tfrac12(*u_i)^t(\Wdg^2 S)(*u_j),
\]
where the $*u_i$ are viewed as columns of length six. We discard
a frame if, for some $p>Y_0$,
\begin{equation}\label{q:sievetest}
       \operatorname{rank}(\Xi\bmod p)<3
       \qquad\text{or}\qquad p^2\mid A_1\Delta ,
\end{equation}
where we make the second test only when $\Xi$ has full rank.
By~\cite[\bsspage{66}{Lemma~16.4}]{cm}, a frame passing both tests
satisfies all the local conditions with zero exponents and weight
one. To apply the lemma, recall that $\alpha_*=d^2\alpha$ and
$\beta_*=(d^2/t_\beta)^2\beta$. Both changes are by unit squares
at $p$, and using $B$ in place of $B/d$ changes the second cubic
coordinate by a unit. The lattices and gluing conditions are
therefore unchanged.

We estimate first the loss for $Y_0<p\le X^\gamma$, where
$\gamma>0$ is small. The condition~\eqref{q:sievetest} has level
$p^2$ by~\cite[\bsspage{47}{(12.2)} and \bsspage{53}{\S14.2}]{cm}, and its $\lambda_p$-measure
is $O(p^{-2})$. To see this, the measure of full rank, by
\cite[\bsspage{56}{(14.6)}]{cm}, is
\[
 \frac{k_p^\circ}{1-p^{-6}}\prod_{i=4}^6(1-p^{-i})=1+O(p^{-2}),
\]
since the three alternating forms must be independent modulo $p$.
On this locus the same formula reduces the second test to
counting in the matrix coordinates. The divisor $A_1\Delta=0$
on independent triples and symmetric matrices is reduced by the
proof of~\cite[\bsspage{47}{Lemma~12.4}]{cm}. For all sufficiently large $p$
its singular locus therefore has codimension at least two, and
so accounts for $O(p^{-2})$ of the residue classes. The smooth
points account for $O(p^{-1})$ of the classes, and exactly one
in $p$ of their lifts modulo $p^2$ lies on the divisor. This proves
the measure estimate. Applying~\eqref{q:master} once for each
additional prime, we lose at most
\[
    O_{T_*}(Y_0^{-1})+
    O_{T_*,Y_0,e}\big(X^{-\sigma_0+O(\theta+\rho+\gamma)}\big).
\]
Here we may drop the other local tests in bounding the loss,
since $mb$ is bounded.

For $p>X^\gamma$ we use~\cite[\bsspage{48}{Proposition~12.5}]{cm} directly.
By~\eqref{q:pf} we have $|c_l|\asymp_{T_*}X^{1/6}R^4$.
On the regular support $\Xi$ has rank three in characteristic zero
and $A_1^2\Delta=4^6\disc(\alpha_*)\ne0$ by~\cite[\bsspage{51}{(13.2)} and \bsspage{17}{(3.12)}]{cm}.
On each dyadic range $V^2\le |c_l|<2V^2$ we have
$V^\gamma\le X^\gamma$, and the normalized frame coordinates
are $O(X^\theta)$ by~\cite[\bsspage{59}{(15.3)}]{cm}. Taking $12\theta<\theta_1$,
in the notation of that proposition, we thus discard
$O(V^{12-\delta_1})$ frames for some $\delta_1>0$. Each has
weight $O(X^{-1}R^{-6})$, so the total loss is
\[
            \ll_{T_*}X^{-1}R^{-6}(X^{1/6}R^4)^{6-\delta_1/2}
               \ll_{T_*}X^{-\delta_1/12}R^{18}=o(1).
\]

Every surviving frame now gives a genuine marked pair. Indeed
$\Xi$ is primitive, so that~\cite[\bsspage{50}{Lemma~13.1}]{cm} gives integral
$(\mathbf u,S)$. The three auxiliary primes guarantee a non-Galois
cubic field and independent classes. The local tests of
Proposition~\ref{q:weight} give the ideal equalities and the
prescribed contents at every prime. In particular, the valuations
and positivity of $\Pi/(8t_\beta^2)$ give $\Pi=8a_0t_\beta^2$.
Both norms are squares since they are squares at every place.

The parameters may therefore be chosen in the following order.
First take $\gamma$ small enough for the intermediate primes.
Then take $\theta$ sufficiently small for both estimates, followed
by $\lambda$ for the upper bound. Finally take $\rho$ sufficiently
small for~\eqref{q:index}, \eqref{q:trunc}, and the last display,
with $\rho<\min(\lambda/2,\delta_1/216)$.

For fixed $T_*$ the lower limit of the surviving sum, as first
$X$, then $e$, and finally $Y_0$ tend to infinity, is at least
\begin{equation}\label{q:low}
                 c_{\calA}\left(\int f\right)\Pr(mb\le T_*).
\end{equation}
Indeed, by~\eqref{q:trunc} the partition costs $o(1)$. In the sum
of~\eqref{q:prob} over the finitely many triples with $mb\le T_*$,
the product of the omitted $u_p^{-1}$ tends to one and the other
factors give precisely the indicated probability in the limit.

\subsection{Removal of the two marks}

We now pass from the weighted counts to $N(X)$. A single pair
can have many more markings than its volume would suggest. What we need is a bound for the \emph{sum} of the errors
over any set of pairs. Let $\mathcal D$ be any subset of the pairs
counted by $N(X)$. We claim that, uniformly in $\mathcal D$,
\begin{equation}\label{q:riemann}
 \sum_{(K,\eta,\beta)\in\mathcal D}
 \ \sum_{\substack{Z\in (L_\eta)_{\rm prim}\\Y\in (L_\beta)_{\rm prim}}}
      \Psi_R(Z,Y)
   =\frac{\#\mathcal D}{\zeta(3)^2}
                  +O_{\Psi,\eps}(X^{1+\eps}/R).
\end{equation}
Both signs of each mark are counted here, in agreement with the
total weight four in Proposition~\ref{q:weight}.

For a smooth compactly supported function $g$ on Euclidean
three-space and a lattice $\Lambda$ of covolume one, the proof
of~\cite[\bsspage{67}{Proposition~17.1}]{cm} gives, uniformly for $R\ge1$,
\[
 R^{-3}\sum_{v\in\Lambda_{\rm prim}}g(v/R)
     =\frac{1}{\zeta(3)}\int g+O_g\big(\lambda_3(\Lambda)/R\big).
\]
The point is to omit the line through a shortest vector before
applying M\"obius inversion. Off this line the error at scale
$R/d$ is $O_g((R/d)^2\lambda_3(\Lambda))$, summable over $d$,
and only two primitive vectors have been omitted. Applying the estimate to the two factors
of each product in $\Psi$ gives an error
$O_\Psi(V/R+V^2/R^2)$ per pair, where
$V=\max\{H(\eta),H(\beta)\}$. By Lemma~\ref{q:oneclass} the
number of pairs with $V\ge U$ is $O_\eps(X^{1+\eps}/U^3)$ for
$U\ge1$. Indeed, once the class of larger height is chosen there
are $O(h_2(K))$ choices for the other, and we use~\cite[\bsspage{6}{(1.2)}]{cm}
and~\eqref{q:cubicbounds} with $\eps/2$. Dyadic summation gives
$\sum V^2\ll_\eps X^{1+\eps}$, proving~\eqref{q:riemann} even
with the errors summed in absolute value.

Take $\eps<\rho$. The exceptional pairs omitted in the upper
bound carry total weight $o(X)$ by~\eqref{q:riemann} applied to
that subset. The upper bound therefore gives
$\limsup N(X)/X\le c_{\calA}\zeta(3)^2$ on taking the integral
of the majorant down to one. In the lower bound the surviving
weights are at most the unrestricted weights in~\eqref{q:riemann},
since every omitted local weight is one and the partition sum
is at most one. Letting $T_*$ tend to infinity in~\eqref{q:low}
and the integral of the minorant tend to one, we obtain the reverse
inequality by~\eqref{q:moment}. This proves~\eqref{q:go}.
The number of non-Galois cubic fields in the interval is asymptotic
to $X/(2r!\,2^s\zeta(3))$ by Davenport and Heilbronn~\cite[Theorem~1]{dh}.
Dividing and summing over dyadic intervals proves
Theorem~\ref{q:pair}.\hfill$\square$

\section{The real sign of a lift}\label{q:sign}

Suppose that $L$ has a real place and that we wish to count ordinary characters
among the lifts of Proposition~\ref{q:lifts}. We must take $\eta$ and $\beta$
trivial at infinity. This gives all the characters counted by $u(L)$ apart from
the rational ones. At each $p\in\SPl$ we fix the cubic algebra and
one orbit of pairs under its automorphism group, requiring
$\beta_p\in\calB_p(\eta)$. At all other primes the condition is
automatic. Thus the groups $R_p(L_p)$, and hence $G(L)$, are fixed.

\begin{prop}\label{q:half}
Fix the local data above, with both classes positive at every
real embedding of $K$. For each independent pair $(\eta,\beta)$
let $n(\eta,\beta)$ denote the number of lifts in
Proposition~\ref{q:lifts} coming from $\Cl(L)$. Then
\[
 \sum_{D_K\le X}n(\eta,\beta)
       =\frac12\sum_{D_K\le X}|G(L)|+o(X),
\]
where both sums run over the fields $K$ and pairs $(\eta,\beta)$
with the given data, and $L$ is the quartic field defined by $\eta$.
\end{prop}
\begin{proof}
If $G(L)$ contains a negative rational class the assertion is exact for every
pair, by twisting by this class. This case is determined by our finite
conditions, by \eqref{q:G} and \eqref{q:Gsign}. Suppose then that every
rational twist in $G(L)$ is positive. The sign of a lift at a real place is the
same for all the real places, and is independent of the lift. We shall prove
equidistribution of this common sign.

We first express the sign in terms of the quartic element
$\kappa$ in~\eqref{q:kap}. The norm of $\kappa$ is a square. Indeed if
$\mathbf v$ is the basis of $I_0$ used for $A'$ then
\[
             \Nm\kappa=\disc(f)\disc(\mathbf v)/A_0^2
\]
and the two discriminants differ by a square. By the description
following~\eqref{q:seq}, either projection of $\kappa$ to $\sq(K)$
restricts to the class of the products $\kappa_i\kappa_j$ in
$\sq(E)$. By~\eqref{q:edge} this is the class of $\beta$. The kernel
of restriction $\sq(K)\to\sq(E)$ is $\langle\eta\rangle$.
We may therefore choose the same projection $\beta$ for $\kappa$
and for an unramified lift given by Proposition~\ref{q:lifts}.
By the first sequence of~\eqref{q:seq} the latter is $d'\kappa$
for some rational squareclass $d'$. All choices of $d'$ have
the same sign.

For each finite prime choose a rational local squareclass $d_p'$ with
$d_p'\kappa$ unramified in $L_p$ and put $\tau_p=(d_p',-1)_p$. Two choices
differ by a class with inertia in $R_p(L_p)$. Every such class takes value $+1$
on $-1$, since by \eqref{q:G} it occurs as the only possibly nontrivial inertia
component of a twist in $G(L)$. The sign $\tau_p$ is therefore well defined. At
$p\notin\SPl$ with $p\nmid mb$ the ideal equality in the proof of
\eqref{q:ideal} shows that the valuations of $\kappa$ are even. In fact the
local norm of $\gR\gC^{-1}$ there is one. Since $p$ is odd, $\kappa$
itself is then unramified and $\tau_p=1$.
Writing $\tau_\infty$ for the common sign of $\kappa$ at the real places,
reciprocity gives the actual sign of the lifted character as
\begin{equation}\label{q:signformula}
       \tau=\tau_\infty\sgn(d')
            =\tau_\infty\prod_{p\in\SPl\ {\rm or}\ p\mid mb}\tau_p .
\end{equation}

It suffices to prove a lower bound of one half of the total
for each sign. Thus we need impose~\eqref{q:signformula} only in
the lower bound of Section~\ref{q:count}, where $mb\le T_*$.
In particular, all finite factors occur at primes up to $Y_0$.
We shall separate the signs before passing from frames to orbits,
since only their product is intrinsic to the pair.

First consider a finite prime. On the regular locus set $\tau_p=1$
if no correction exists or both answers are possible. The resulting
function is locally constant. The
separable algebra $\Qp[T]$ is locally identified by Hensel lifting, the cyclic
module coordinate can be chosen on a neighborhood, and the trace equations for
$\epsilon$ give a continuous nonzero coordinate in every factor. Consequently
the conditions on $\kappa$ for each of the finitely many possible corrections
are locally constant. On the compact set cut out by $\ordp P_*<e$ a fixed
congruence level suffices. The sign is unchanged by determinant-one basis changes fixing
the first column and by $S\mapsto S+rD$, since a scalar translation
of $T$ leaves $f'(T)$ unchanged. Under the exterior square of
$g\in\SL_4(\Zp)$ the matrices $A',T$ go to $g^{-t}A'g^{-1}$
and $gTg^{-1}$, respectively. This is a change of module coordinate
and preserves the class of $\kappa$. These are exactly the
invariances required in~\cite[\bsspage{53}{\S14.2}]{cm}. In particular we need
no invariance under the full local special orthogonal group.

At infinity we work on the regular real frames for which both
classes are positive at every real embedding. If $K$ is totally real, the six edge labels
are real and distinct, and hence all four vertices are real. If
$K$ is complex, conjugation transposes two partitions and so is
a transposition of vertices. In either case the product of the
coordinates of $\kappa$ at any two real vertices is positive
by~\eqref{q:edge}, which holds also on this real open set. Thus
$\tau_\infty$ is well defined and locally constant. Normalizing a
frame by $\rho_l=\sqrt{|c_l|}$ scales $A'$ by $\rho_l^{-3}$
and $T$ by $\rho_l^{-2}$ up to translation, by~\cite[\bsspage{58}{proof of Lemma~14.5}]{cm}. Hence it scales $\kappa$ by the positive
factor $\rho_l^{-3}$.

Consider now the involution $(-I_6,1)$ in the two real orthogonal
groups. By~\cite[\bsspage{50}{(13.1)} and \bsspage{16}{(3.10)}]{cm} it sends $(\mathbf u,S)$ to
$(-\mathbf u,-S)$. Thus $A'$ changes sign and $T$ is unchanged,
so that $\tau_\infty$ changes sign. The Pfaffian, the mark tests,
the discriminant and the real measure are unchanged. So too is
$W_{R_0}$, since the involution preserves the norms and absolute
invariants in~\cite[\bsspage{59}{(15.3)}]{cm} and commutes with the integral
changes of frame in~\cite[\bsspage{60}{(15.4)}]{cm}.

It is essential to apply this involution at the real place alone.
Applied to an integral representative, it replaces $\kappa$ by
$-\kappa$ and hence also reverses $\tau_2$, since $(-1,-1)_2=-1$.
The sign of the lifted character would then be unchanged.

We therefore take the difference of the two signed counts of
frames before sieving at $p>Y_0$. Separate the finite tests
according to the values of the $\tau_p$. For each choice, apply
\cite[\bsspage{54}{Proposition~14.2, (14.3)}]{cm} at each nonzero
Pfaffian, multiplying the real test by $\tau_\infty$. This
multiplier is locally constant on the regular locus, so the
derivative bounds are unchanged. The real integral over both
components vanishes by the involution, whatever the finite signs.

For fixed $T_*,Y_0,e$ the number and levels of the finite tests
are bounded. By~\eqref{q:pf} only $|c_l|\ll_{T_*} X^{1/6}R^4$
occur. Thus, with $0<\delta<1$ as in the cited estimate, the
normalized difference is
\[
 \ll_{T_*,Y_0,e} X^{-1+O(\theta+\rho)}
       \sum_{1\le n\ll_{T_*} X^{1/6}R^4} n^{5-\delta}
 \ll_{T_*,Y_0,e} X^{-\delta/6+O(\theta+\rho)}=o(1)
\]
on taking $\theta$ and then $\rho$ sufficiently small. Each sign
therefore gives half the unsigned sum up to $o(1)$. The sieve
loss for either sign is at most the unsigned loss. Passing to
the limits as in Section~\ref{q:count} gives half the lower bound
in~\eqref{q:low} for each sign. By~\eqref{q:signformula} all
representatives of a surviving pair give the same sign, so the
multiplicity of Proposition~\ref{q:weight} is unchanged.

Applying~\eqref{q:riemann} to the subset of pairs with either
prescribed sign gives at least half the mass of
Theorem~\ref{q:pair} for each sign. Their sum is the full mass, proving
equality. Since each pair has the same number $|G(L)|$ of lifts,
summing over dyadic intervals proves the proposition.
\end{proof}

\section{The mean number of characters of a quartic field}\label{q:deduce}

\subsection{Quartic fields with prescribed completions}

To deduce Theorem~\ref{q:local} from the count of pairs in
Theorem~\ref{q:pair}, we first compute the number of quartic
fields with given local data. Fix the
signature of $L$ and its completions $B_p$ at the primes in a
finite set $\SPl$ containing $2$. We require $p\nmid t$ at every
other prime. Thus $t$ is fixed. For each $p\in\SPl$ let $A_p$ be the cubic resolvent algebra of
$B_p$, and $\Omega_p$ the orbit of the class $\eta_p$ giving $B_p$ under $\aut
A_p$. There is an exact sequence
\[
  1\longrightarrow V^{G_{\Qp}}\longrightarrow\aut B_p
     \longrightarrow\operatorname{Stab}_{\aut A_p}(\eta_p)
                \longrightarrow1 .
\]
Indeed the kernel consists of equivariant translations, and a permutation of
the directions lifts precisely when it preserves the affine action up to
translation. Since $|V^{G_{\Qp}}|=|C(A_p)|$, \eqref{q:t} gives
\begin{equation}\label{q:denlocal}
  \frac{|\disc B_p|_p}{|\aut B_p|}
   =|t|_p^2\frac{|\disc A_p|_p}{|\aut A_p|}
                           \frac{|\Omega_p|}{|C(A_p)|}.
\end{equation}
At a remaining prime, summing over the orbits in $C(A_p)$
cancels the denominator $|C(A_p)|$ (cf.~\cite[proof of Theorem~3.38]{bhs}).
Summing over the cubic algebras then gives $1+p^{-1}+p^{-2}$
by~\cite[Proposition~2.3]{mass}.

Write $N_{r,s}(X)$ for the number of non-Galois cubic fields of signature
$(r,s)$ and discriminant of absolute value at most $X$. Recall
that $a_\infty=2^{-(r+s-1)}$. Let $n_\eta$ denote the number of sign patterns of $\eta$ at
infinity giving the prescribed signature of $L$. By the quartic counting theorem with local
specifications \cite[Theorem~2]{bsw}, the number of our quartic fields with
$D_L\le X$ is asymptotic to
\begin{equation}\label{q:den}
        N_{r,s}(X/t^2)\, a_\infty n_\eta
           \prod_{p\in\SPl}\nu_p(A_p)
                    \frac{|\Omega_p|}{|C(A_p)|}.
\end{equation}
Indeed the local conditions are acceptable by \eqref{q:t}. The finite mass is
the product of \eqref{q:denlocal} times $1-p^{-1}$ at the specified primes and
$1-p^{-3}$ elsewhere. The ratio of the archimedean factors is $a_\infty n_\eta$, as
one sees by using $1/(2r'!\,2^{s'}s'!)$ for signature $(r',s')$ in degrees
three and four.

\subsection{The contribution of the nonrational characters}

Let $n_+$ denote the number of ordered pairs of real patterns permitting a
lift, and $n_u$ the corresponding number when all the real components of the
lift agree. By the last paragraph of Section~\ref{q:lift} we have
\[
\begin{array}{c|c|c|ccc}
  \text{Signature of }L &(r,s)&a_\infty&n_\eta&n_+&n_u\\ \hline
    (4,0)&(3,0)&1/4&1&4&1\\
    (2,1)&(1,1)&1/2&1&1&1\\
    (0,2)&(3,0)&1/4&3&6&6 .
\end{array}
\]
At each $p\in\SPl$ take $\eta_p\in\Omega_p$ and $\beta_p\in\calB_p(\eta_p)$.
All these pairs satisfy \eqref{q:symbol}. The size $|\calB_p(\eta_p)|$ is
independent of the choice within $\Omega_p$. By Theorem~\ref{q:pair} the number
of independent pairs with a lift for $D_K\le X/t^2$ is asymptotic to
\[
 N_{r,s}(X/t^2)\,2a_\infty^2 n_+
          \prod_{p\in\SPl}\nu_p(A_p)
            \frac{|\Omega_p|\,|\calB_p(\eta_p)|}{|C(A_p)|^2}.
\]
By Proposition~\ref{q:lifts} we multiply by $|G(L)|/2$ to count the nonrational
narrow characters of the quartic fields. The denominator two accounts for the
two choices $\beta,\beta+\eta$ over the same coset. Both are
counted, since $\eta_p\in\calB_p(\eta_p)$ and the two choices
give the same set of lifts at infinity. On dividing by
\eqref{q:den} we obtain the mean number of nonrational characters
\[
      a_\infty\frac{n_+}{n_\eta}
         \prod_{p\in\SPl}\frac{|R_p(B_p)|\,|\calB_p(\eta_p)|}{|C(A_p)|}
               = a_\infty\frac{n_+}{n_\eta}\,2^{\omega(t)},
\]
by \eqref{q:dim}. For the mean with all real components equal we replace $n_+$
by $n_u$. For the ordinary mean we then divide by two if $L$ has a real
embedding, by summing Proposition~\ref{q:half} over the finitely
many local orbits of pairs. Adding the rational characters gives
exactly the three formulae of Theorem~\ref{q:local} for our fixed local data.

\subsection{Passage to an acceptable family}

So far we have confined the overramified finite primes to a fixed
finite set. To pass to an arbitrary acceptable family we first
fix $t$ and impose the given conditions through $Y$, with $Y$
larger than every prime divisor of $2t$. This is a finite union
of the cases just considered. By acceptability, once $Y$ is large
enough any field failing a remaining condition must have
$p^2\mid D_L$, hence $p^2\mid D_K$, for some $p>Y$. By~\eqref{eq:tailbound} the total contribution of
all such fields, to either the numerator or the denominator, is
\[
 \ll_t\sum_{\substack{D_K\le X/t^2\\ p^2\mid D_K\ {\rm for\ some}\ p>Y}}
       h_2^+(K)^2\ll_t X/Y+X^{1-\delta}
\]
for some $\delta>0$. Indeed, writing $h^+=h_2^+(K)$, we have
$(h^+)^2=1+3(h^+-1)+(h^+-1)(h^+-2)$. Apply~\cite[\bsspage{69}{Theorem~18.1}]{cm}
to fields, single narrow characters, and independent pairs of narrow
characters, first without restrictions and then with $p^2\nmid D_K$
for all $p>Y$. The latter conditions are allowed with modulus one, so the error
is uniform in $Y$. Subtraction gives the second bound, since the excluded local mass
at $p$ is $O(p^{-2})$. We may thus let $Y$ tend to infinity after $X$.

It remains to sum over $t$. By \eqref{eq:tailbound}, for some absolute $C$,
\[
 \sum_{\substack{D_L\le X\\t(L)>T}}\big(h_2^+(L)+w(L)\big)
       \ll\sum_{t>T} C^{\omega(t)}
           \sum_{D_K\le X/t^2} h_2^+(K)^2
       \ll X\sum_{t>T}\frac{C^{\omega(t)}}{t^2}
       \ll_\eps X T^{-1+\eps}.
\]
Here the unrestricted sum of $h_2^+(K)^2$ is $O(X/t^2)$
by~\cite[\bsspage{1}{Theorems~1.1 and~1.2}]{cm} and~\cite[Theorem~1]{dh}, since
$h_2^+(K)=h_2(K)$ for a complex cubic field. Thus we may sum the
numerators and denominators separately over $t$. The quartic counting
theorem~\cite[Theorem~2]{bsw} gives the indicated local masses.
The products for the rational characters and $w$ converge absolutely,
since at all sufficiently large $p$ the excluded algebras have mass
$O(p^{-2})$ and $b_p=O(p^{-2})$. This proves Theorem~\ref{q:local}.\hfill$\square$

\section{Evaluation of the constants}\label{q:eval}

It remains to evaluate the three local averages occurring in
Theorem~\ref{q:local}. We assign to each quartic \'etale algebra
$B$ over $\Qp$ probability proportional to $|\disc B|_p/|\aut B|$.
Let $w_p=2$ if $p$ is overramified in $B$, and $w_p=1$ otherwise. We shall compute the means of $w_p,g_p,s_p$, where
$g_p=|R_p(B)|$ and $s_p=\sum_{\chi\in R_p(B)}\chi(-1)$ as in
Section~\ref{q:lift}.

\subsection{The probability of overramification}

Among pairs of ternary quadratic forms yielding quartic rings
maximal at $p$, the proportion for which $p$ is not overramified
is $1-b_p$, as one sees by dividing~\cite[(37)]{bh} by~\cite[(35)]{bh}.
For the calculation at $2$ it is useful to give the three
overramified types separately. By~\cite[Proposition~2.1]{mass}
(see also~\cite[Lemma~23]{hcl}), totally ramified quartic fields,
fields with ramification index and residue degree both two, and
products of two ramified quadratic fields have respective masses
$p^{-3}$, $p^{-2}/2$, and $p^{-2}/2$. Dividing their sum by the
total quartic mass~\cite[Proposition~2.3]{mass} gives, for every $p$,
\[
               b_p=\frac{p^{-2}+p^{-3}}{1+p^{-1}+2p^{-2}+p^{-3}}
                   =\frac{p+1}{p^3+p^2+2p+1}.
\]

For odd $p$ there is just one nontrivial quadratic character on the units. Its
pullback is unramified precisely when $p$ is overramified, as follows by
testing the parity of the valuation of a ramified squareclass in each factor.
Its value on $-1$ is $(-1)^{(p-1)/2}$. We obtain
\[
       \EE w_p=\EE g_p=1+b_p,\qquad
                      \EE s_p=1+(-1)^{(p-1)/2} b_p .
\]

\subsection{The calculation at two}

By Proposition~\ref{q:dimension}, $R_2(B)$ is trivial unless
$2$ is overramified. The three nontrivial quadratic characters
of $\Z_2^\times$ are
represented by the squareclasses $-1,2,-2$, with respective values
$-1,1,-1$ on $-1$. We compute the mass for which any one of
these characters belongs to $R_2(B)$.

Fix a representative $d\in\{-1,2,-2\}$, and let $c$ be the
discriminant exponent of $\Q_2(\sqrt d)$, so that $c=2,3,3$,
respectively. Put $x=2^{-c}$. Twisting by the unramified class
$5$ leaves $c$ unchanged. We claim that all three types of overramification contribute
the same mass, namely $x^2/2$.

Suppose first that $B$ is a product of two ramified quadratic
fields. For either factor $H$, the restriction of $d$ to $H$
is unramified if and only if $H$ is one of
$\Q_2(\sqrt d)$ and $\Q_2(\sqrt{5d})$. Indeed the unramified
squareclasses of $H$ are represented by $1,5$. Each choice has
mass $x/2$, giving $(x/2+x/2)^2/2=x^2/2$ for the product.

Suppose next that $B$ is a field of ramification index and
residue degree two. Let $U$ be its unramified quadratic subfield, and
let $\epsilon$ represent its nontrivial unramified squareclass.
The field must be $U(\sqrt d)$ or $U(\sqrt{\epsilon d})$, by
the same argument over $U$. Both have relative discriminant
exponent $c$, since unramified base change and unramified twisting
preserve the conductor of a ramified character. The absolute
discriminant factor is thus $x^2$. Dividing by the two relative
automorphisms and then by $|\aut U|=2$ gives $2x^2/(2\cdot2)=x^2/2$.

Finally, suppose that $B$ is a totally ramified quartic field.
Again $1,5$ represent the unramified squareclasses. Thus
the field must contain one of the two ramified quadratic fields
$H$ in the first case. It cannot contain both, as their compositum
contains $U$. For each choice of $H$ the discriminant of $H$
contributes $x^2$ in the discriminant formula for the tower.
By Serre's mass formula~\cite{serre}, the totally ramified quadratic
extensions of $H$ have mass $1/2$, since its residue field has order two.
Dividing also by $|\aut H|=2$
and summing over $H$ gives $x^2/2$.

In the last two calculations, division by the order of the
automorphism group of the base is justified by orbit-stabilizer.
The indicated intermediate field is unique in each tower, and a
base automorphism lifts precisely when it fixes the relative
isomorphism class.

Thus the three characters belong to $R_2(B)$ with respective
probabilities $1/4,1/16,1/16$ conditional on overramification,
since its mass is $3/8$ and each corresponding numerator is $3x^2/2$.
We count each character separately, so linearity of expectation
and $b_2=3/17$ give
\[
 \EE w_2=\frac{20}{17},\qquad
 \EE g_2=1+\frac3{17}\left(\frac14+\frac2{16}\right)=\frac{145}{136},
 \qquad \EE s_2=1-\frac3{17}\frac14=\frac{65}{68}.
\]

\subsection{The products}

Multiplication gives
\[
        \Avg w(L)=\frac{20}{17}P,\qquad
        \Avg |G(L)|=\frac{145}{136}P,\qquad
        \Avg\prod_p s_p=\frac{65}{68}Q .
\]
By \eqref{q:Gsign}, the rational characters thus contribute
$(145P+130Q)/272$ to the ordinary average if $L$ has a real
place, and $145P/136$ otherwise. By Theorem~\ref{q:local}, the
nonrational characters contribute
\[
                \frac{5P}{34},\qquad \frac{5P}{17},\qquad
                \frac{10P}{17},
\]
respectively, in the three signatures. Adding gives the first
column of averages in Theorem~\ref{q:main}. For the narrow class
group the rational contribution is always $145P/136$, to which
we add $20P/17$, $10P/17$, and $10P/17$, respectively. This gives
the second column and proves Theorem~\ref{q:main}.\hfill$\square$

To see that the first average in Theorem~\ref{q:main} is
strictly less than $5/4$, we bound the tails of the two products. Since
$0<b_p<p^{-2}$, the omitted tail of either product beyond $n$ is between
$1-1/n$ and $(1-1/n)^{-1}$, with lower bound $1$ for $P$. Taking
$n=10\,000\,000$ gives
\[
             1.24999224 < \frac{185P+130Q}{272} < 1.24999242 .
\]
Here the finite products may be bounded using only integer
arithmetic. Starting with $10^{30}$, multiply successively by
the rational factors, rounding down at each step for the lower
bound and up for the upper bound. Divide by $10^{30}$ before
applying the tail bounds.

\subsection*{Acknowledgments}

This work represents a human--AI collaboration between the
author and Claude and GPT. The key ideas were human, but  the relevant computations were greatly aided by AI. I am very  thankful to Aaron Landesman, Peter Sarnak, Arul Shankar, Ariel Shnidman, Artane Siad,  Ashvin Swaminathan, and Melanie Matchett Wood for helpful conversations. 
I am also very grateful to the National Science Foundation for its kind
support (Grant DMS-2302590).

\end{document}